\documentclass[11pt,a4paper]{article}
\usepackage[margin=23mm,hmargin=22mm,bottom=26mm,footskip=12mm]{geometry}
\usepackage{amsmath,booktabs,array,tabularx}
\ifdefined\XeTeXrevision
  \usepackage{unicode-math}
  \providecommand{\square}{\mdlgwhtsquare}
\else
  \usepackage[T1]{fontenc}
  \usepackage{lmodern}
  \usepackage{amssymb}
\fi
\usepackage{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\usepackage{bookmark}
\hypersetup{
  pdflinkmargin=0.25pt,
  pdftitle={Setup-Free, NIZK-Free Tight Quantum-CCA2 Encryption with Matching Modulus Laws from Plain LWE},
  pdfauthor={Qian Peng and Peiwei Wu},
  pdfsubject={Matching structural modulus bounds for twin-slot encryption and a single-execution quantum CCA2 reduction},
  pdfkeywords={plain LWE, quantum chosen-ciphertext security, statistical extraction, modulus bounds}
}
\ifdefined\XeTeXrevision
  \makeatletter
  \newsavebox{\hmlinkbox}
  \def\hmitalicshape{it}
  \def\hyper@linkstart#1#2{%
    \leavevmode\begingroup
    \edef\hmlinktarget{#2}%
    \Hy@pstringdef\hmlinktarget{\expandafter\HyperDestNameFilter\expandafter{\hmlinktarget}}%
    \ifx\f@shape\hmitalicshape \kern.09em\fi
    \setbox\hmlinkbox=\hbox\bgroup}
  \def\hyper@linkend{%
    \egroup
    \dimen@=\wd\hmlinkbox
    \ifx\f@shape\hmitalicshape \advance\dimen@ by .08em\fi
    \@pdfm@mark{ann width \the\dimen@\space
      height \the\dimexpr\ht\hmlinkbox+.4pt\relax\space
      depth \the\dimexpr\dp\hmlinkbox+.4pt\relax\space
      <</Type/Annot/Subtype/Link\Hy@setpdfborder\Hy@setpdfhighlight
      /A<</S/GoTo/D(\hmlinktarget)>>>>}%
    \box\hmlinkbox
    \ifx\f@shape\hmitalicshape \kern.08em\fi
    \endgroup}
  \def\@cite#1#2{[\kern.05em{#1\if@tempswa , #2\fi}\kern.05em]}
  \makeatother
\fi
\ifdefined\pdfinfoomitdate
  \pdftrailerid{}
\fi
\newcommand{\unnumbered}[1]{\section*{#1}\addcontentsline{toc}{section}{#1}}
\newcommand{\eprint}[1]{\mbox{\href{https://eprint.iacr.org/#1}{ePrint #1}}\kern.4pt}
\newcommand{\doi}[1]{\mbox{\href{https://doi.org/#1}{\nolinkurl{#1}}}\kern.4pt}
\newcolumntype{R}[1]{>{\raggedright\arraybackslash}p{#1}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}

\makeatletter
\let\partline\l@part
\renewcommand*\l@part[2]{\partline{#1}{#2}\vskip 1pt}
\renewcommand*\l@section{\vskip 3pt\@dottedtocline{1}{0em}{3.2em}}
\makeatother
\title{Setup-Free, NIZK-Free Tight Quantum-CCA2 Encryption with Matching Modulus Laws from Plain LWE}
\author{Qian Peng\thanks{Corresponding author: \href{mailto:qianpeng@student.unimelb.edu.au}{\texttt{qianpeng@student.unimelb.edu.au}}.} \and Peiwei Wu}
\date{2027-01-02}

\begin{document}
\maketitle

\begin{abstract}
For the twin-slot interface with read-once rowwise gadget evaluation and statistical extraction, we prove matching upper and lower modulus bounds $q=\widetilde{\Theta}(n^{5/2}\sqrt{T_e})$. Here $n$ is the plain LWE dimension and the centered binomial error has variance $T_e/2$. Our perfectly correct encryption scheme needs no setup, noninteractive zero-knowledge proofs or random oracles. For each stated quantum chosen-ciphertext game and score direction, the reduction takes one plain decision-LWE instance, runs the adversary at most once and has coefficient $K=32$ with no final additive error. A salted tree makes authentication cheaper without lowering the modulus needed to hide the inactive pad. We prove this by bounding displacement of the joint decryption word on the residue torus, accounting for wraparound and shared projection masks. The lower bound does not extend to arbitrary lattice encryption. Security assumes decision LWE separately at each error scale. The constant-error endpoint is formal, not a security recommendation.
\end{abstract}

\unnumbered{Introduction}
At linear error variance, read-once rowwise evaluation and statistical extraction in our twin-slot interface require the cubic modulus of our earlier construction~\cite{PengWu120}, up to logarithmic factors. To see why cheaper authentication does not suffice, consider changing one pad bit. A shift of the inactive secret can compensate for that change in its own slot, but the same secret enters a word shared by both slots. The joint noise must hide the shift. This constraint persists across the gadget bases, digit distributions and verification codes allowed in Part~I.

Let $L=2^{\max(4,\lceil\log_2 n\rceil)}$ and fix an efficiently specified integer $1\le T_e\le L^2$. For errors $\chi=\mathrm{Bin}(2T_e,1/2)-T_e$, the least modulus in this interface, up to logarithmic factors, is
\[
  \boxed{q=\widetilde{\Theta}\!\left(n^{5/2}\sqrt{T_e}\right).}
\]
The $T_e=L$ row of the version 1.2.0 parameter table~\cite{PengWu120} thus has the right cubic order. The exponent rises to $7/2$ at $T_e=L^2$ and falls to $5/2$ at $T_e=1$.

The multi-user games allow adaptive challenges and full secret-key disclosures at other receivers. Only the literal two-swap rule needs a larger native message width here. In the purified game we bound the probability of a Test win minus that of a Fake cheat, not the absolute difference.

\paragraph{The constant-error endpoint.}
At $T_e=1$, $\chi=\mathrm{Bin}(2,1/2)-1$ is a \emph{nonuniform ternary error} with $\Pr[-1]=1/4$, $\Pr[0]=1/2$ and $\Pr[1]=1/4$. The modulus calculation still applies, but it does not justify security. The binary restriction of Brakerski, Langlois, Peikert, Regev and Stehl\'e~\cite{BLPRS} concerns the \emph{secret}, not the error. The small-error results of Micciancio and Peikert~\cite{MPsmall} limit the sample count; our assumption must allow any polynomial number of samples.

\clearpage
\unnumbered{Comparison with prior work}
The distinction between an upper bound and a matching law lies in what the joint word reveals.
In Part~I the projections \eqref{eq:A3} give the lift \eqref{eq:B2}. Variation at two successive reads,
moment bounds and conditioning on all masks yield \eqref{eq:B1}. With \eqref{eq:A7} this limits noise
overlap. Only the packet argument in \eqref{eq:E5} also needs separation. Either route gives
\eqref{eq:E4}. In Part~II the decoder, norm bound, path plan and two tests give \eqref{eq:16}; the
outer comparisons enter in \eqref{eq:26} to \eqref{eq:28}. Part~III.1 checks the hypotheses and traces
the five factors in III.1.4. The size bounds are separate.

The first release~\cite{PengWu100} and the cubic-modulus construction~\cite{PengWu120} are in the same Zenodo series. Table~\ref{tab:profiles} compares parameter choices, not implementations. At linear error variance, both \eqref{eq:E4} and the search in Part~II give the earlier cubic exponent.

\begin{table}[ht]
\centering\small
\caption{Modulus orders up to powers of logarithms. Earlier upper bounds are from the parameter table in~\cite{PengWu120}.}
\label{tab:profiles}
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lccc@{}}
\toprule
Error parameter & Standard deviation & Version 1.2.0 upper bound & Matching order here \\
\midrule
$T_e=1$ & $1/\sqrt{2}$ & --- & $n^{5/2}$ (formal) \\
$T_e=L=\Theta(n)$ & $\sqrt{L/2}$ & $n^3$ & $n^3$ \\
$T_e=L^2=\Theta(n^2)$ & $L/\sqrt{2}$ & $n^{7/2}$ & $n^{7/2}$ \\
\bottomrule
\end{tabular*}
\end{table}

\paragraph{Constructions and reduction loss.}
One decision instance need not mean one row. With $N$ receivers and $Q$ challenges, the test may need $\max\{1,NrH,Qb,Nm\}$ rows in the notation of Section~2. Neither the binary-secret result~\cite{BLPRS} nor the sample-restricted small-error results~\cite{MPsmall} justify the ternary-error assumption at these counts.

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}R{.30\linewidth}Y@{}}
\toprule
Precedent & Relation to the present construction \\
\midrule
Micciancio--Peikert~\cite{MPtrap} & Lattice trapdoors, inversion and CCA encryption provide the gadget lineage. We use a certified prefix for exact inversion; the modulus lower bound instead concerns the joint word in a statistical switch. \\[3pt]
Han--Liu--Wang--Gu~\cite{HLWG} & Their standard-model LWE result for classical multi-user, multi-challenge CCA with adaptive corruptions reports quadratic loss in the security parameter, independent of user and ciphertext counts. Its score differs from ours. \\[3pt]
Alamati--Maram~\cite{AM} & Their qCCA game has a classical challenge pair and quantum decryption. Their framework includes an LWE instantiation via quantum adaptive trapdoor functions. \\[3pt]
Abdolmaleki et al.~\cite{Simulation} & Their quantum variant of Naor--Yung~\cite{NY} uses simulation-soundness for consistency. Our joint word and private check require neither a proof system nor a common reference string. \\
\bottomrule
\end{tabularx}
\end{center}

\paragraph{Games and access.}
Our public-key analogue of Boneh and Zhandry~\cite{BZ} pairs classical challenges with quantum decryption. In Chevalier, Ebrahimi and Vu~\cite{CEV}, the circuit and the literal swaps both return the submitted message on a match, but only the swaps require a larger native domain here. The revised game of Benedikt, Gagliardoni and Struck~\cite{BGS} consumes an input and measures a valid tag class. Part~II proves the comparisons directly, without relying on security results from recent preprints.

\paragraph{Related quantum techniques.}
In the quantum random-oracle model, Chen et al. study finite reductions without quantum random-access memory~\cite{ChenFO} and linear query depth with one input copy~\cite{ChenCopy}. Neither resource counts adversary executions. Equivocable signature encodings~\cite{CFG} and splitting unforgeability for message authentication~\cite{Jha} concern different verification tasks.

\clearpage
{\small\tableofcontents}
\clearpage
\part{The structural lower bound}
\renewcommand{\thesection}{\Alph{section}}

An integer lift can be large yet vanish modulo the ciphertext modulus. We therefore measure the shift induced by changing the inactive pad on the residue torus, without imposing a decoder's norm cutoff. Theorem~1 bounds this displacement from below; Theorem~2 converts it to a modulus requirement. Neither concerns the hardness of a lattice problem.

\section{The extraction interface}

Let $q=2^w$ be polynomial in $n$, with $w\ge 3$, and let the integer $T_e\ge1$ be polynomial in $n$. We assume $q\ge 32(T_e+1)$ and write $t=T_e$
in this part. Sizes called near-linear are in $[n/P,nP]$ for some fixed polylogarithm $P$ in $n$. We write
$\lesssim_{\log}$ and $\gtrsim_{\log}$ for inequalities up to such factors. These factors can depend on the
family, never on its sampled values. An inverse polylogarithmic lower bound includes a constant. All
asymptotic statements are for sufficiently large $n$.

\subsection{Slot and switch}

Let $d=n+1$, $v=2d$, $A=\operatorname{diag}(A_0,A_1)$, with each $A_j$ of size $d\times m$, $m$ near-linear
and $m\ge 4nw$. The displacement $\Delta=q/2+1$ is a fixed public parameter, odd and hence invertible modulo
$q$. The inactive index is $a$. In the statistical experiment its matrix has the form
\[
 A_a=\begin{bmatrix} W\\ \Delta^{-1}(\omega^\top W+e^\top)\end{bmatrix},
 \qquad u=(-\omega,\Delta),\qquad A_a^\top u=e, \tag{A1}\label{eq:A1}
\]
where $W$ is uniform of size $n\times m$, $\omega$ is uniform and the entries of $e$ have law
$\operatorname{Bin}(2t,1/2)-t$. All these draws are independent. The corresponding vector in the two-slot
space, zero in the retained half, is $\bar u$. For one tag the joint matrix is $Y$ of size $v\times o$ with
$o$ near-linear. A repetition has two secret vectors $s_j$, bits $b_j$ and public observations
\[
       c_j=A_j^\top s_j+\epsilon_j,\qquad
       z_j=(s_j)_d+\Delta b_j,\qquad
       h=Y^\top(s_0;s_1)+\zeta. \tag{A2}\label{eq:A2}
\]
All repetitions in a packet share $Y$. The terms $\epsilon_j,\zeta$ are encryption noises. The
row error $e$ of \eqref{eq:A1} is fixed for the receiver.

For finite laws $\mu,\nu$, total variation and overlap satisfy
\[
  \mathrm{TV}(\mu,\nu)=\tfrac12\sum_z|\mu(z)-\nu(z)|,\qquad
  \sum_z\min(\mu(z),\nu(z))=1-\mathrm{TV}(\mu,\nu).
\]
We analyze two specifications of statistical extraction.

\begin{itemize}
\item \textbf{T\kern0pt ranslation of the noise law.} The proof requires overlap bounded below by a fixed positive
constant between the joint noise and its translate by $Y^\top\bar u$, on all but a negligible fraction of
the pre-payload environments. This includes a proof requiring a constant bound strictly below one on the
bit-to-bit TV via the translated noise kernels.
\item \textbf{Statistical extraction from the packet.} The law of the public pre-mask observations and bit
strings is independent of the two messages to be masked. The inactive string of $u_0$ bits is processed by
any deterministic function with public seed to give a $j_0$-bit pad. Here $j_0\ge1$, $u_0/j_0\le P$ and
$u_0$ is polynomial. One requires negligible TV for replacing the pad by uniform given the observations, or
for changing the message it masks by XOR, for every message pair. The observations include the public
matrices, tag and all of \eqref{eq:A2}. Section E gives the separation conditions on the data words for this
version and proves the conclusion for the public marginal. Independent product noises give a stronger
conclusion even without the rate restriction.
\end{itemize}

Let $\mathcal P$ collect all public pre-payload data: the matrices, tag, public evaluation data and any
seed already chosen and public. Both laws use the same preliminary stop rule and the same
message-independent law up to masking, including the stop flag. On survival, the final side information
includes $\mathcal P$, the visible words and scalars and any later public seed. A lower bound on
translated-noise overlap suffices to control a comparison through those kernels; small observation TV
alone need not imply such overlap.

A successful switch needs negligible abort
probability in the statistical experiment, or an efficient abort check that is negligible at the uniform
endpoint under the assumed security of the matrix change. Section F addresses this point explicitly.

\subsection{Gadget evaluation}

The $D=nw$ selectors $\xi$ are the unsigned binary digits of $\theta\in\mathbb Z_q^n$ by coordinate:
$\theta(x)_h=\sum_{r=0}^{w-1}2^r x_{h,r}$ and $\theta(\xi)=\theta$. Each program reads every $(h,r)$
exactly once, in a fixed permutation, not an arbitrary encoding. We first use a common order. Section D.1 allows different fixed orders and
groups of rows. The public matrices at the successive reads are
\[
       Y_i=A R_i+\xi_i G_i,\qquad
       R_i\in\mathbb Z^{2m\times g_i},\quad
       G_i\in\mathbb Z_q^{v\times g_i},\qquad g_i\le nP. \tag{A3}\label{eq:A3}
\]
The $R_i$ have independent entries distributed as differences of two independent fair bits, independently
across layers. The proof also works for independent identically distributed symmetric integer entries with a
fixed bound and fair parity. Fix the bases $G_i$, public random tapes for digit choices, the verification
rule, and the planned tag data independently of these masks, conditional on the slot and other initial data.
There is no requirement of independence among the digit tapes themselves.

Each of $b\le nP$ programs uses its own fresh uniform row $U_\lambda\in\mathbb Z_q^n$. At issuance its
scalar input is
\[
            y_\lambda=U_\lambda\theta+c_\lambda .
\]
The initial data include the secret, offsets, bases, digit tapes, planned tag data and terminal matrices.
Conditional on this data, all the fresh rows and all mask entries are drawn independently with the laws
above. Offsets may encode a path and hidden noise. The terminal result, evaluated on a hypothetical selector
string $x$ with corresponding residue vector $\theta(x)$, is
\[
  T_\lambda(x)=B_\lambda\,
           \operatorname{round}(y_\lambda-U_\lambda\theta(x)),
 \qquad \operatorname{round}(z)=\mathbf1_{[q/4,3q/4)}(z\bmod q). \tag{A4}\label{eq:A4}
\]
A public summand fixed in the initial data can be added; it cannot be chosen after observing row values.
At the selected inputs the sum of the terminals and that summand vanishes.
All matrices $B_\lambda$ have size $v\times o$ and are fixed before the rows and masks. Only the terminal
functions matter, so equivalent branching programs are allowed. Section D below identifies the precise
variation property that can replace \eqref{eq:A4}.

At each state use public child matrices $C_0,C_1$, choose an integer digit matrix $K$ with
\[
          G_iK=C_1-C_0\bmod q,\qquad C=C_0+Y_iK. \tag{A5}\label{eq:A5}
\]
Entry magnitudes of the digits are at most $P$. The choice may depend on the state, its own input row and
scalar, the deeper public tables, initial data and digit tapes. It cannot read $R_i,Y_i$ or any shallower
masks or projections. State transitions on the selected and hypothetical paths use the program inputs and
read bits, independently of the projection arrays. Programs do not use one another's fresh rows. The
starting public values are added with the fixed term to make $Y$. All these rules hold before preliminary
aborts. It suffices to have a potential draw on which they hold, even when its implementation stops early.

We use the following nondegeneracy condition on the verification code. At least $n^2/P$ pairs $(\lambda,j)$
have
\[
                        2 B_\lambda[:,j]\ne 0\bmod q. \tag{A6}\label{eq:A6}
\]
It suffices that this hold with inverse polylogarithmic probability over the initial data, before the
independent masks and rows. This is a rank requirement in a particularly weak form. For example, suppose at
least $n/P$ single flips at a passing path require the noiseless gadget output by itself to determine the
low two bits of all $v$ secret coordinates. For each flip $B_\lambda^\top s$ then has at least $4^v$
possible values. The coordinates of order at most two together have at most $2^v$ possible values since they
depend only on $s\bmod 2$. The remaining coordinates therefore number at least $v/w$. This proves
\eqref{eq:A6} with a possibly different $P$. If every nonzero verification result has this recovery
property, even the count of flips follows when the passing fraction on fair bits is at most $2^{-n/P}$ and
zero means passing. Fixing just the bits with nonzero coefficients to a passing assignment suffices for
zero. The code in Part II satisfies a stronger rank test on explicit bits.

\subsection{Joint noise}

For a residue vector $x$ write $f(x)_j=\exp(2\pi\mathrm i x_j/q)$. Regard complex vectors as real vectors
with twice the dimension. On each surviving fiber of $\mathcal P$, each repetition has fresh joint
noise $\zeta$ with the specified conditional law, independent of that repetition's payload bits,
secrets, data noises and the private pre-payload coins given $\mathcal P$ and survival. This marginal
condition does not require independence across repetitions. Their laws may differ. Assume
\[
  \min_j |\mathbb E f(\zeta)_j|\ge 1/P,\qquad
             \|\operatorname{Cov}_{\mathbb R} f(\zeta)\|\le P. \tag{A7}\label{eq:A7}
\]
The bounds are uniform in the specified data. Independent coordinates in $[-q/8,q/8]$ suffice, including
triangular noises at all smaller scales. Indeed the cosines are at least $1/\sqrt2$ and each two-dimensional
covariance has norm at most one. The second-moment version permits correlated coordinates. It suffices to
impose these requirements on a set of columns fixed before row and mask exposure on which \eqref{eq:A6}
holds. Then project throughout: all column counts, character costs $L(x)$ and large-shift events
(including $p_{\rm big}$) use only that set. The displacement theorem itself is independent of the noise law.

\section{Displacement theorem}

Only the residue of a shift matters. Its periodic cost is
\[
       L(x)=\sum_j\big(1-\cos(2\pi x_j/q)\big)
            =\tfrac12\|f(x)-\mathbf1\|_2^2 .
\]
Uniformly in $x$, this is between $8\|[x]_q\|_2^2/q^2$ and $2\pi^2\|[x]_q\|_2^2/q^2$, with centered
representatives $[x]_q$. Put
\[
         S=mt n,\quad \rho=\min(1,DS/q^2),\qquad
         H_*= n\min(1,n\rho).
\]

\noindent\textbf{Theorem 1.} Under A.1--A.2, on the potential draw before aborts,
\[
   \Pr\{L(Y^\top\bar u)\ \gtrsim_{\log}\ H_*\}
                          \ \gtrsim_{\log}\ 1 . \tag{B1}\label{eq:B1}
\]
In particular $H_*=\min(n,n^2Dmt n/q^2)$, and $n^2Dmt n=\widetilde\Theta(n^5t)$. The two implicit
polylogarithms in \eqref{eq:B1} are fixed independently of $q$ within the size assumptions.

The difficulty is that every input row sees the same projection masks. We first compare two copies of
one row. A second difference at successive reads forces a digit column to change in many positions
often enough to give a periodic displacement as we expose the masks. Only after fixing all masks do we
combine the rows: independent resampling then supplies the factor $n$ from their number. The two copies
compare distributions, not executions of the adversary.

\subsection{Fixing initial data}

Except with negligible probability $W$ has row rank $n$ modulo two. A union bound over nonzero binary row
combinations costs at most $2^{n-m}$. Also $\|e\|_2^2\asymp mt$ and $\max_k |e_k|\le\sqrt t\,\log n$ except
with negligible probability. For the latter use the elementary tail in Part II \S~2.1. For the former the
upper tail follows from its net estimate (or the same proof with dimension $m$). For the lower tail one
coordinate has second moment $t/2$ and fourth moment at most $3t^2/4$ by expanding the independent centered
bits. Cauchy--Schwarz gives $\Pr(e_k^2\ge t/4)\ge1/12$. The probability that fewer than $m/24$ coordinates
qualify is at most $\exp(m/24)(1-(1-\exp(-1))/12)^m$, by applying Markov to the exponential of minus the
count. We also require at least $m/4$ odd coordinates of $e$, which fails with exponentially small
probability by the same argument, since the binomial parity is fair. We fix initial data with these
properties and \eqref{eq:A6}. This discards only negligible mass from an inverse polylogarithmic event.

Write $R_i^{(a)}$ for the inactive row block. Along a selected path \eqref{eq:A5} gives $C=C_{\xi_i}+AR_iK$
modulo $q$. Thus the cancellation in A.2 yields
\[
             Y^\top\bar u=\sum_{\lambda} T^{\rm sh}_\lambda\bmod q,\qquad
    T^{\rm sh}_\lambda=\sum_i K_{i,\lambda}^\top (R_i^{(a)})^\top e, \tag{B2}\label{eq:B2}
\]
where $K_{i,\lambda}$ is taken at that path's state. We keep the right-hand sums as integers until applying
a periodic function. Conditional on the masks and initial data the summands indexed by $\lambda$ are
independent through their input rows. They need not be centered.

\subsection{Propagation of a difference}

For a fixed finite signed combination of states at a layer, take its chosen children, with the same
coefficients. The corresponding public combination equals the child combination plus $A R_i k$, where $k$ is
the same combination of one column of the digits. This holds also across two executions of a row program
using different rows and the same mask array. Expose masks from deeper layers first. If $k=0\bmod q$ the
combination is unchanged. Otherwise let $2^\alpha<q$ be the common power of two of $k$ in the residue ring.
In each row of $R_i^{(a)}$, the parity of the dot product with $k/2^\alpha$ is a fair bit. The first $n$
rows of $A_a$ give $W$, of full binary row rank. Consequently the inactive first $n$ coordinates of the new
combination have \textbf{point mass at most $2^{-n}$}, even after their fixed translation. Indeed the
increment divided by $2^\alpha$ has $n$ independent parities. In particular, a nonzero terminal combination
remains nonzero up to any specified higher layer except with probability at most $D2^{-n}$ by iteration.
This proof uses no uniformity assumption on the entire public projections in \eqref{eq:A1}.

Fix a pair in \eqref{eq:A6}, and an index $i<D$. Compare $K_{i,\lambda}[:,j]$ for two independent choices of
$U_\lambda$, writing $k_i$ for their difference. For a fixed row look at the four states after reads
$i,i+1$, using the selected prefix and every assignment to those two bits. Continue with the selected
suffix. The four terminal scalars in \eqref{eq:A4}, ordered by flips, have arguments
\[
                 c_\lambda,\quad c_\lambda+x,\quad
                 c_\lambda+y,\quad c_\lambda+x+y .
\]
Each displacement is a signed power of two times the corresponding uniform coordinate of the input row. The
two tests of whether the first and second single flips change the original rounded bit are independent fair
bits. For different coordinates this follows by translating each displacement by $q/2$. For the same
coordinate the two powers are distinct. Conditional on the displacement with the higher power, adding $q/2$
to the displacement with the lower power is a permutation of its fiber and interchanges its answers. Signs
do not affect the argument.

With probability $1/16$ the two individual flips both change the bit for the first copy and neither changes
it for the second. The alternating difference of the four scalars in the first copy then differs from that
of the second by an integer of magnitude 1, 2 or 3. To see it, for baseline zero the first difference is
$-2$ or $-1$ and the second is 0 or 1. For baseline one the signs reverse. Orientation of actual children
can only reverse the common sign. Since a nonzero column in \eqref{eq:A6} has order at least four, the
corresponding difference of alternating terminal columns is nonzero.

Propagate this eight-term combination from the terminals back through the selected suffix, stopping at the
children of read $i+1$. Except with probability $D2^{-n}$ it is still nonzero. The difference, across
copies, of the differences of read-$(i+1)$ digits at the two states reached after read $i$ must then be
nonzero modulo $q$, by \eqref{eq:A5}. Expose $R_{i+1}$. The difference across copies of the two read-$i$
child differences now has point mass at most $2^{-n}$ by the same parity argument. To make this step
explicit, let $C_{bc}$ be the column at the state after the two actual input bits $b,c$ and let $\partial$
mean first copy minus second copy. Write $d_b$ for the read-$(i+1)$ digit column after choosing $b$. Then
\[
\begin{aligned}
 G_{i+1}\partial(d_1-d_0)&=\partial(C_{11}-C_{10}-C_{01}+C_{00})\ne 0,\\
 G_i k_i&=\partial(C_{1,\xi_{i+1}}-C_{0,\xi_{i+1}})
       +A R_{i+1}\partial(d_1-d_0).
\end{aligned}
\]
The terms on the right other than $R_{i+1}$ are fixed at its exposure. These equations hold modulo $q$.

For $s=\lfloor n/[4(w+\lceil\log_2(2+g_i)\rceil)]\rfloor$, the number of images under $G_i$ of residue
vectors supported on at most $s$ positions is at most $(1+g_i q)^s\le2^{n/2}$ for large $n$, simply by
listing positions and values with padding. Thus the preceding event forces more than $s$ nonzero entries
except with probability at most $2^{-n/2}$. This count allows fully dense $G_i$. We have proved, for every
such $i$ and pair,
\[
      \Pr(\|k_i\|_2^2\gtrsim_{\log} n)\ge 1/32,\qquad
               \|k_i\|_2^2\lesssim_{\log} n\quad\text{always}. \tag{B3}\label{eq:B3}
\]
For \eqref{eq:A4}, the same $1/32$ bounds the probability of more than $s$ nonzero \emph{residues}
from below: the losses from $1/16$ vanish. Integer energy alone would not give the small-modulus case.
No independence between different indices $i$ is asserted.

\section{One row on the residue circle}

Many changed digits need not imply a large residue. For a column $j$, consider the two copies of row $\lambda$ in B.2 with the initial data fixed. The
difference of their integer contributions in \eqref{eq:B2} is
\[
             Z=\sum_{i=1}^D X_i,\qquad X_i=e^\top R_i^{(a)} k_i .
\]
Fix both row draws for exposure of the masks. Conditional on all deeper layers, $k_i$ is already fixed. The
conditional mean of $X_i$ is zero, its conditional variance is
$\operatorname{Var}(R_i[1,1])\|e\|^2\|k_i\|^2$, and its conditional exponential moment at $x$ is at most
$\exp(x^2 PS/2)$ after increasing $P$ by a fixed power of logarithms. The exponential bound follows by
multiplying the bounded symmetric single-entry estimates $\cosh(y)\le\exp(y^2/2)$, with the entry bound
included in $P$. A single $P\ge2$ also suffices for $\mathbb E X_i^2\ge S/P$ for each $i<D$ on a pair in
\eqref{eq:A6}, by \eqref{eq:B3}. This latter expectation averages both row draws as well.

The increments are orthogonal in second moment. For $Z_l=\sum_{i=1}^l X_i$, iterating the exponential bound
and integrating the resulting tail gives
\[
\begin{aligned}
 \mathbb E Z_l^2&\ge l S/P &&(l<D,\ \text{pair in (A6)}),\\
 \mathbb E Z_l^4&\le 16(lPS)^2 &&(l\le D,\ \text{every pair}).
\end{aligned} \tag{C1}\label{eq:C1}
\]
The lower bound averages the two rows (equal rows would give zero). The fourth moment bound holds
even conditional on both rows and the layers deeper than $l$. In detail
the two-sided tail is at most $2\exp(-z^2/(2lPS))$ and the fourth moment is its integral against $4z^3\,dz$.
The increments at indices above $l$ can already cause arbitrarily many wraps.

For an active pair we claim
\[
             \mathbb E[1-\cos(2\pi Z/q)]\gtrsim_{\log}\rho . \tag{C2}\label{eq:C2}
\]
When $q^2\ge 1024 P^3 S$, we can limit the variance of the part we resample by stopping at
\[
       l=\min\!\left(D-1,\left\lfloor\frac{q^2}{1024 P^3 S}\right\rfloor\right).
\]
Resample the masks $1,\ldots,l$ independently, holding fixed the two rows and the deeper layers. The
difference $V$ of the two full sums is the difference of two conditionally independent copies of $Z_l$, each
of conditional mean zero. Thus
\[
    \mathbb E V^2\ge 2lS/P,\qquad \mathbb E V^4\le64(lPS)^2 .
\]
For the second inequality apply the conditional tail proof with doubled variance proxy. The contribution to
$\mathbb E V^2$ from $|V|>q/2$ is at most $4\mathbb E V^4/q^2\le lS/(4P)$. On the rest $1-\cos(2\pi V/q)\ge8
V^2/q^2$. Writing the cosine cost as half the squared chord length, the triangle inequality gives $\mathbb
E[1-\cos(2\pi V/q)]\le4\mathbb E[1-\cos(2\pi Z/q)]$. This proves \eqref{eq:C2} since
$lS/(Pq^2)\gtrsim_{\log}\rho$. The floor loses at most a factor two.

If $q^2<1024P^3 S$, retain only the last random increment in the exposure order, at $i=1$. For the centered
bit-difference law its conditional characteristic function at $2\pi/q$ equals
\[
           \prod_{k,r}\cos^2(\pi e_k k_1[r]/q).
\]
If $q^2>m$, every argument is $o(1)$, since $\|k_1\|_\infty\le2P$, $\|e\|_\infty\le\sqrt t\log n$ and $t\le
q/32$. The product has modulus at most $\exp(-c\|e\|^2\|k_1\|^2/q^2)$ for an absolute $c>0$. For general
bounded symmetric entries with fair parity, the same bound with a different constant follows from $1-\cos
x\ge c'x^2$ near zero and the variance lower bound. By \eqref{eq:B3} with probability at least $1/32$ the
deficit from unit modulus is at least a constant times $\min(1,S/(Pq^2))$, after enlarging $P$ if needed.
This is inverse polylogarithmic in the present range.

If $q^2\le m$, on the support event proved in B.2 choose one $r$ with $k_1[r]\ne0\bmod q$. For each odd
$e_k$ the corresponding factor has modulus at most $1-c/q^2$. Indeed if $B,B'$ are independent mask entries,
the squared modulus is the cosine mean at $2\pi e_k k_1[r]\,(B-B')/q$. With probability $1/2$ their
difference is odd, giving a nonzero residue with cosine deficit at least $8/q^2$. At least $m/4$ such
coordinates give a constant deficit for the product. In both cases the deeper sum can contribute any phase,
and the real part after rotation is at most the modulus. This proves \eqref{eq:C2} even when the unwrapped
displacement could be much larger than $q$.

\section{Combining the rows and columns}

The rows share their masks, so we cannot multiply their unconditional character means. Given the fixed initial data, let $\mathcal M$ denote the mask arrays and define
\[
 a_{\lambda j}=1-\left|\mathbb E_{U_\lambda}
       \exp(2\pi\mathrm i T^{\rm sh}_\lambda[j]/q)\right|^2\in[0,1]
\]
conditional on $\mathcal M$. This equals the conditional expectation of the one-row cosine cost for two
independent rows sharing $\mathcal M$. Equation \eqref{eq:C2} gives $\mathbb E a_{\lambda
j}\gtrsim_{\log}\rho$ for each active pair. For every pair Jensen and \eqref{eq:C1} give
\[
            \mathbb E a_{\lambda j}^2\lesssim_{\log}\rho^2, \tag{D1}\label{eq:D1}
\]
using $1-\cos x\le x^2/2$ and the trivial bound one. In particular the mean in \eqref{eq:C2} cannot be due
solely to a very rare configuration of the masks.

There are at least $n/\operatorname{polylog}(n)$ columns each with at least $n/\operatorname{polylog}(n)$
active rows. Indeed if there are $B_*$ active pairs, columns with fewer than $B_*/(2o)$ contribute at most
half of them, and every column contributes at most $b$. For any such column let
$A_*=\sum_{\lambda}a_{\lambda j}$. Then
\[
           \mathbb E A_*\gtrsim_{\log} n\rho,\qquad
           \mathbb E A_*^2\lesssim_{\log} (n\rho)^2 .
\]
The latter follows by Cauchy--Schwarz without joint independence. For a nonnegative variable $U$ with
positive mean,
\[
             \Pr(U\ge\mathbb EU/2)\ge(\mathbb EU)^2/(4\mathbb EU^2) \tag{D2}\label{eq:D2}
\]
by Cauchy--Schwarz on this event. Applying \eqref{eq:D2}, with inverse polylogarithmic probability
$A_*\gtrsim_{\log}n\rho$.

Resample \textbf{all} rows independently keeping the masks, and write $x,x'$ for the two joint shifts in
\eqref{eq:B2}. The conditional cosine cost at column $j$ of their difference has mean exactly
\[
           1-\prod_\lambda(1-a_{\lambda j})
              \ \ge\ 1-\exp(-A_*)\ \ge\ (1-e^{-1})\min(1,A_*).
\]
Summing the resulting expectations on the many columns proves $\mathbb E L(x-x')\gtrsim_{\log} H_*$. To get
a probability bound at this scale, the integer differences $Z_\lambda$ in a fixed column are conditionally
independent and centered given $\mathcal M$. Expanding the fourth power of their sum, only the single fourth
powers and products of second moments remain. By \eqref{eq:C1} and Cauchy--Schwarz their total after
averaging is bounded by $48 b^2(DPS)^2$. It follows that
\[
  \mathbb E L(x-x')^2
   \ \lesssim_{\log}\ o^2\min\{1,b^2(DS)^2/q^4\}
   \ \lesssim_{\log}\ H_*^2.
\]
Here we squared the sum of column costs by Cauchy--Schwarz. Applying \eqref{eq:D2} again and using
$L(x-x')\le2L(x)+2L(x')$ proves \eqref{eq:B1} by the union bound and equal marginals. Averaging over the
initial event in B.1 preserves the inverse polylogarithmic probability. $\square$

\noindent\textbf{Generality of the argument.} Only the alternating terminal difference in B.2 used
\eqref{eq:A4}. It suffices on the indicated set of pairs, at each adjacent pair of reads, that two
independent local inputs give different alternating terminal columns with inverse polylogarithmic
probability. This condition is about the function of the \emph{hypothetical} selector string. Correct
evaluation is required at all those strings with the specified program transitions. The same argument works
with terminal tables of arbitrary width in states and with arbitrary methods of producing digits satisfying
\eqref{eq:A5} and the exposure rule. With this weaker variation hypothesis, replace the literal $1/32$
in the support and energy estimates and their uses by an inverse polylogarithm. No generic-group or
random-oracle idealization is involved.

\subsection{Joint evaluation of small groups}

Fix a partition into disjoint groups of size at most a fixed polylogarithm $P_g$, their read orders and
the relevant columns before drawing rows or masks. Each group program has terminal output the sum of its
\eqref{eq:A4} terms. Each program may have its own fixed permutation of the reads, even on the same shared
projections. The exposure rule applies in each program's own order, and intermediate tables must not
give access to other rows. Alternatively, each program may have independent masks. The lower bound
needs no restriction on state width.

Count a group and column as active if any member is active at that column. The count drops by at most $P_g$.
In B.2, hold both copies of all other rows in a group fixed and sample the active member in the first copy,
also fixing its second copy. In the first copy, the events of both individual flips changing the bit and
neither changing it each have probability $1/4$. Their possible alternating contributions are disjoint
modulo $q$ by \eqref{eq:A6}. A fixed target cannot occur on both events. Thus the alternating difference
across copies is nonzero with probability at least $1/4$, even with arbitrary offsets from the other
members. The propagation argument uses \eqref{eq:A5} once per read of this program. Its digit
\textbf{difference between two copies} is bounded by $2P$ per entry, independent of the group size.
Equations \eqref{eq:B3}, \eqref{eq:C1}, \eqref{eq:C2} and \eqref{eq:D1} therefore hold for the group. Each
calculation exposes masks in the order for that group alone. In \S~D the product and the expansion of the
fourth moment condition on all masks before using independence between groups. They require no common
exposure order. This proves \eqref{eq:B1} unchanged up to logarithms.

\subsection{Correlated masks above the small-modulus range}

There is a useful relaxation of the mask distribution for $q^2/(mnt)$ growing faster than every fixed power
of $\log n$. This includes $q=\widetilde\Theta(n^2)$ and every larger polynomial exponent for $t=\Theta(n)$.
The small-modulus characteristic-function step is unnecessary in this range. We still require the fresh rows
to be independent of the entire mask array given the initial data. In each program's reverse exposure order, conditional on
deeper masks and the fixed initial data, the following two requirements suffice.

\begin{itemize}
\item For every residue digit column $k\ne0$, the maximum point mass of $W R_i^{(a)}k\bmod q$ is at most
$2^{-n/P_m}$ for a fixed polylogarithm $P_m$.
\item For every real digit column $k$, the scalar $X=e^\top R_i^{(a)}k$ is centered, its conditional
variance is at least $\|e\|^2\|k\|^2/P_m$, and its conditional moment generating function at every real $z$
is at most $\exp(P_m z^2\|e\|^2\|k\|^2/2)$.
\end{itemize}

In B.2 replace $n$ in the numerator defining $s$ by $n/P_m$ and the two exponential error bounds by
$D2^{-n/P_m}$ and $2^{-n/(2P_m)}$. These errors are still negligible and \eqref{eq:B3} loses only
logarithms. The second condition gives \eqref{eq:C1} with another polylogarithm. In \S~C sample the first
$l$ layers from their joint \textbf{conditional} law given all deeper layers, independently of the first
realization of those $l$ layers. The tail proof by iterated conditioning applies unchanged, and
$q^2\ge1024P^3 S$ eventually. The rest of the argument conditions on all masks at once. This proves
\eqref{eq:B1} and hence Theorem 2 in this range without entrywise independence. As an example, conditionally
on fixed side data one can multiply an independent ternary block on the right by any integral square matrix
invertible modulo two whose real singular values lie between $1/P_m$ and $P_m$. The parity argument applies
to the transformed column and the moment estimates follow by the singular value bounds, enlarging the
polylogarithm. The resulting columns can be correlated.

\section{Why statistical extraction needs a larger modulus}

Let $x=Y^\top\bar u$ and let $\nu$ be a joint noise law for a fixed public environment. Write $\tau_x\nu$
for its translate. Under \eqref{eq:A7}, the real vectors of character means for $\nu$ and $\tau_x\nu$ have
squared distance at least $2L(x)/P^2$. Their covariance norms are at most $P$ because translating rotates
the two real coordinates of each character. Project on the line of the two means and split it at their
midpoint. Chebyshev on each side proves the overlap inequality
\[
       \sum_z\min\{\nu(z),\nu(z-x)\}
                   \le \min(1,4P^3/L(x)). \tag{E1}\label{eq:E1}
\]
An upper bound of one is understood at $L(x)=0$. This argument uses the actual noise distribution on
residues. It allows a bias depending on the public data. For independent coordinates a stronger estimate
follows from the affinity $\sum_z\sqrt{\nu(z)\nu(z-x)}$. At one coordinate the TV is at least half the
character mean separation. The squared TV is at most twice one minus the affinity, by Cauchy--Schwarz on
square roots. Multiplying affinities bounds the overlap by
\[
                         \exp(-L(x)/(4P^2)). \tag{E2}\label{eq:E2}
\]

\subsection{Passing to public packet laws}

We give the details for \eqref{eq:A2}. They prevent a conclusion about a noise comparison alone from being
mistaken for a conclusion about the pad. Assume the data noises lie coordinatewise in $[-C,C]$, $C\le q/32$.
Assume the retained data word determines its secret on this support, and its matrix has no vector with last
coordinate $\Delta$ whose image has centered magnitudes at most $t$. These properties hold for the certified
slot in Part II under the margin $(a_0+1)(C+t)<q/4$ in \eqref{eq:4}. They may hold except with negligible
probability. Alternatively take the inactive index as fixed and known for the comparison, and omit the
second retained-slot condition. \textbf{These are statistical separation conditions}, independent of whether
a particular private decoder is given to any party.

With negligible exception there is no nonzero $v_0\in\mathbb Z_q^n$ with all entries of $W^\top v_0$ of
centered magnitude $\le q/8$. For one fixed nonzero vector each residue is uniform on a nontrivial subgroup
of a cyclic group of order a power of two. At most half that subgroup lies in this interval, by pairing
points separated by $q/2$. Independence gives the union bound $q^n2^{-m}$. Consequently the displacement
with prescribed last coordinate and small image in \eqref{eq:A1} is unique, since a difference has last
coordinate zero and residual magnitudes at most $2t\le q/8$. If the slot index is hidden, the retained
property distinguishes the two supports. In particular $x$ is a function of the public matrices and tag on
this event. This use of uniqueness is purely a statement about fibers of finite probability spaces.

On survival condition on $\mathcal P$ and the visible data words and scalars of one repetition, omitting
the joint word. For each inactive bit hypothesis with positive conditional mass, $z_a$ fixes the last
coordinate, and the rest of $s_a$ is unique by the same separation of $W$. When both hypotheses have mass,
the difference from bit zero to bit one is exactly $-u$. Indeed adding $u$ to the latter secret makes the
last coordinates equal and leaves residual difference of magnitude at most $2C+t<q/8$. The retained secret
is common. The possible conditional joint-word laws are therefore two translations separated by $x$ up to
sign. The same conclusion holds if one retains only the public pre-payload data satisfying separation and
large $L(x)$, since these conditions are public properties of the fibers. The simulated secret masks and the
path preimages need never be given away.

For any two prior weights summing to one, the sum of the smaller \textbf{weighted} masses is bounded by the
unweighted overlap. Writing $h_2$ for binary entropy, concavity on posterior distributions gives the
conditional entropy of one bit after including the joint word at most
\[
             h_2(\min(1/2,\,4P^3/L(x))) . \tag{E3}\label{eq:E3}
\]
Indeed average the smaller posterior probability, then apply Jensen, using $h_2(p)=h_2(1-p)$. A single
possible bit has zero entropy. Equation \eqref{eq:E2} can replace the rational term. Additional observations
can only lower conditional entropy on average within a fixed public environment. Summing \eqref{eq:E3} over
the repetitions bounds the conditional entropy of the entire inactive string, hence also of any
deterministic pad derived from it and public data. There is no need for independence between different
repetitions for this entropy bound if the within-repetition conditions above hold.

\subsection{Quantitative consequence}

Let $P$ bound both the parameter in \eqref{eq:A7} and $u_0/j_0$. If $L(x)\ge 2^{12}P^7$, then \eqref{eq:E3} times
$u_0$ is at most $j_0/4$, using $h_2(p)\le 3\sqrt p$ on $[0,1/2]$. This follows from $-p\ln
p\le(2/\exp(1))\sqrt p$ and $-(1-p)\ln(1-p)\le p$, then division by $\ln 2$.

For a law on $j_0$ bits of average TV $\delta'$ from uniform given side information, conditional entropy is
at least $j_0-h_2(\delta')-\delta' j_0$. To prove this, couple to conditional uniform by matching the common
masses first. The mismatch indicator costs at most $h_2(\delta')$ bits and a mismatch costs at most $j_0$
more. Thus entropy at most $j_0/4$ forces $\delta'\ge 1/16$ even for $j_0=1$. Average over the public
environments with the large shift. Equally, a uniform average of all XOR translates of a pad is uniform
conditional on the side information. By convexity of TV some fixed message change from zero has gap at least
the gap to uniform. Sampling a uniform change and including its value in the side information also attains
at least this much distance, by averaging over disjoint classical blocks. These statements apply to the
projected packet observations even if the full packet contains further checks and signatures. For
\eqref{eq:E2}, if $u_0$ is any fixed polynomial, a sufficiently large polylogarithmic threshold in $L(x)$
gives $o(1)$ total entropy, including for one output bit.

\begin{samepage}
\noindent\textbf{Theorem 2 (modulus floor).} Under A.1--A.3, with the optional extensions of D.1--D.2 in
their respective ranges, statistical extraction with negligible failure requires the following bound. The
first specification of A.1 concerns translation. The packet version additionally assumes the data separation
conditions in E.1.
\[
                       q\ \gtrsim_{\log}\ n^{5/2}\sqrt t . \tag{E4}\label{eq:E4}
\]
For a quantitative version let $p_{\rm sep}$ be the total probability of a separation exception. For the
packet comparison write $\delta_{\rm pkt}$ for the TV gap to uniform or the maximum over fixed message
changes. Include the same stop flag on both sides. In the bounded-rate case define $p_{\rm
big}=\Pr[L(x)\ge2^{12}P^7]$ before stopping. Then
\[
                16\delta_{\rm pkt}+p_{\rm stop}+p_{\rm sep}
                          \ \ge\ p_{\rm big}. \tag{E5}\label{eq:E5}
\]
Indeed the surviving, separated, large-shift public fibers have mass at least $p_{\rm big}-p_{\rm
stop}-p_{\rm sep}$. Their contribution to the TV gap to uniform is at least one sixteenth of that mass, and
the maximum gap over message changes dominates the gap of the uniform mixture. In the product case use the
larger threshold if needed for a polynomial repetition count. For the first specification, \eqref{eq:E1}
gives the same conclusion with the probability of violating the required overlap in place of $16\delta_{\rm
pkt}$, increasing the threshold by a constant depending on that overlap and omitting $p_{\rm sep}$.

\end{samepage}

Equation \eqref{eq:B1} supplies fixed polylogarithms $P_1,P_2$ such that the probability of $L(x)\ge H_*/P_1$ is
at least $1/P_2$. If $H_*/P_1$ reaches the threshold above, either an inverse polylogarithmic fraction
aborts or the required statistical distance is at least inverse polylogarithmic. Negligible abort and
negligible statistical error force $H_*\le\operatorname{polylog}(n)$ eventually. Since $n$ exceeds every
fixed polylogarithm eventually, the definition of $H_*$ implies \eqref{eq:E4}. The same reasoning covers any
fixed nontrivial overlap requirement outside a negligible exceptional set, by \eqref{eq:E1}. The proof gives
an eventual lower bound, even for an irregular sequence of parameter choices. $\square$

\section{Relation to a single-execution proof}

The branch reserved for a positive gap in Part II \S~13 can absorb costs below a fixed fraction of $q^{-n}$.
Equations \eqref{eq:B1} and \eqref{eq:E3} concern an inverse polylogarithmic obstruction. In particular
simply revising constants in that accounting cannot remove it.

An abort can remove at most its own probability mass. On the unconditioned potential draw denote the large-shift event by
$G$. If an abort before the payload has probability $p_{\rm stop}$, the mass of surviving $G$ is at least
$\Pr(G)-p_{\rm stop}$. The public separation argument and \eqref{eq:E3} apply to this surviving mass, with
no need for the private stopping rule to be public, since the joint noise is fresh after stopping decisions.
The same statement for a change of the unobserved data law by negligible TV follows by the triangle
inequality. In the comparison of Part II, an efficiently implemented stop in \eqref{eq:A1} has negligible
probability if the matching uniform-matrix stop does and the assumed decision distributions are
computationally indistinguishable. This follows by applying the definition of indistinguishability to the
simulator's stop flag, with all its other coins generated locally. The uniform bound follows from the
certified endpoint by statistical closeness. This logical implication uses only the security assumption
already in the proof. It does not apply any certified-key moment bound to the auxiliary matrix. Without
computational assumptions the lower bound remains the unconditional abort-or-distance dichotomy.

One user and one issued packet suffice for necessity, regardless of how the proof later combines users,
games or decision comparisons. This is a bound for the statistical algebraic switch. It does not assert that
all proofs must employ that switch. In particular the conclusion says nothing about a construction using
exceptional tags outside these hypotheses, a different private evaluation model, or a computational change
in place of statistical extraction.

\clearpage
\part{Matching construction and security proof}
\setcounter{section}{0}
\renewcommand{\thesection}{\arabic{section}}

\section{Result and conventions}
We retain two-slot recovery and challenge headers from version 1.2.0~\cite{PengWu120}. Replacing candidate records by independent tree salts changes the hash inputs, hidden path, collision argument, row counts and modulus search. Arabic section and equation numbers refer to this part unless noted.

We use the public-key analogue of Boneh and Zhandry (BZ)~\cite[Definition 4.6]{BZ}, two readings of Chevalier, Ebrahimi and Vu (CEV)~\cite[Definition 3]{CEV}, and the revised purified game of Benedikt, Gagliardoni and Struck (BGS)~\cite[Definition 25]{BGS}. Sections~11 and~12 specify the recording maps and the 22 December 2026 Test and Fake rules, respectively.

\subsection*{Main theorem: adaptive multi-user IND-qCCA2}
For $n\ge2$, let $L=2^{\max(4,\lceil\log_2 n\rceil)}$ and fix a polynomial-time integer function $1\le T_e\le L^2$. The parameter search of Section~2 gives $q=2^w=\widetilde O(n^{5/2}\sqrt{T_e})$ and $D=nw$. Key generation in Sections~3.1--3.6, the inner algorithms in Section~3.8 and the outer algorithms in Section~9.1 give perfectly correct, setup-free encryption. Security assumes plain decision LWE at \emph{this} modulus, error law and sample count, separately for each choice of $T_e$.

\emph{Endpoint qualification.} At $T_e=1$ the error $\chi=\mathrm{Bin}(2,1/2)-1$ is nonuniform ternary: $\Pr[-1]=1/4$, $\Pr[0]=1/2$, $\Pr[1]=1/4$. At this formal endpoint the parameter and correctness claims are unconditional. Neither the binary-secret result~\cite{BLPRS} nor the sample-restricted small-error results~\cite{MPsmall} establish the requisite polynomial-sample assumption.

For each row of the game table, each clocked quantum adversary and the indicated directed score $a$, there is an efficient decision test $\mathcal R$ with

\[
 \boxed{\quad a\ \le\ 32\,g(\mathcal R),\qquad
 g(D)=\Pr[D(\mathrm{LWE})=1]-\Pr[D(\mathrm{uniform})=1].\quad} \tag{1}\label{eq:1}
\]
The test takes one classical instance of at most $\max(1,NrH,Qb,Nm)$ rows and runs the adversary at most
once. Here $N,Q$ bound users and challenges; Section~2 gives the dimensions. Quantum hardness of this
distribution bounds each directed advantage by a negligible function. There is \textbf{no additive term in
\eqref{eq:1}}: Sections~6 and~13 account for nonzero statistical distances inside the test.

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}R{.43\linewidth}Yl@{}}
\toprule
Experiment & Directed score & Native width $\ell$ \\
\midrule
BZ public-key analogue, coherent decryption & either direction of the output-one gap & $\ell\ge1$ \\
Consumed Type-2 left/right, fixed-tape image exclusion & either direction of the output-one gap & $\ell\ge1$ \\
CEV \S~5.1, Lemma 2 and Fig. 1 recording circuit & real minus recorded-random, or the reverse & $\ell\ge1$ \\
CEV \S~5.1, literal \S~3.3 two involutions & either direction, as for the circuit & $\ell\ge64D$ \\
BGS Def. 25, purified general-PKE game & Test win minus Fake cheat & $\ell\ge1$ \\
\bottomrule
\end{tabularx}
\end{center}

All rows allow the full domain of width $64D+\ell_{\rm app}$ for application width $\ell_{\rm app}$.
Embedding short strings does not give literal CEV on a one-bit domain: substitution and Fourier operations
use the \textbf{entire native domain}. Only BGS tags use a permutation, either the explicit clock-indexed
post-quantum PRP of \S~12 or an ideal uniform permutation. Section~12.5 gives a separate asymptotic result
for one fixed efficient family. The finite bound does not cover arbitrary externally fixed PRPs.

We extend the single-receiver games to $N$ independent public keys. Polynomially many adaptive challenges
may interleave with all permitted calls under one global side or Test bit. The receiver and native width of
each challenge are classical. Classical calls measure their classical fields.

Disclosures return the complete stored receiver key, including its public copy, consistently on repetition.
The sets of challenged and disclosed receivers must stay disjoint, whichever request comes first. Invalid
commands give fixed responses with no log change. Public encryption, including fresh classical coins shared
by a superposition, can always be run locally. Tagged BGS interfaces are specified in \S~12. Queries and the
adversary's workspace can be arbitrarily entangled with one another, earlier answers and any inaccessible
reference independent of the challenger's fresh coins. No call requires a classical description of a state.

A coherent XOR decryption interface acts by
\[
 |i,c,z\rangle\ \longmapsto\ |i,c,z\oplus \operatorname{out}(i,c)\rangle . \tag{2}\label{eq:2}
\]
The output encodes success and length, with a distinct failure code. Any sufficient polynomial capacity
works with unique lengths and zero padding. Invalid addresses and alternate encodings fail. Receiver, ciphertext, answer and an
optional enable bit may all be coherent. The call type and scheduling are classical. A clean computation
computes the answer in scratch, XORs, and reverses the scratch computation. Classical state is shared within
each classical history. We never keep a record of a coherent address. For absolute gaps the two fixed
orientations give $|a|\le32\max_{\pm}|g(\mathcal R_\pm)|$. Each orientation is a uniform one-run program.
The theorem makes no claim that a single run can estimate an unknown sign. BGS has a one-sided score. In all
games the adversary must terminate with a bit by the clock, using a fixed default on malformed final
outputs.

The scheme is stateless and perfectly correct. Ciphertext and public key lengths are $\widetilde
O(n^2+n\ell)$ and $\widetilde O(n^3)$ bits respectively. No NIZK, QA-NIZK, CRS, ROM, QROM or additional
computational assumption is used. All parameter growth in the algorithm depends only on the security
parameter and message width. The finite range in this proof is $1\le N\le 2^J$, total challenges $Q\le2^J$,
total decryption calls $T\le2^J$, and in BGS a bound $1\le F\le2^J$ on all forward tag evaluations, ordinary
tagged encryptions and challenges combined. Here $J=\max(4,\lceil\log_2 n\rceil)^2$. The bound $T$ counts
all types of decryption request together. We may round it up to the next power of two, with minimum one,
within the same range. A detector run internally on a classical request is handled locally. \textbf{Every
polynomial clock eventually lies in that range.} The algorithms do not impose cutoffs on real users. We make
no finite claim outside the range. A reduction allocates tables of size polynomial in the actual call
bounds.

\subsection*{What a replay reveals}

For a native bit string $x$, only the body of a ciphertext depends on the message once we fix the tape.
The header encrypts a fresh, short description of a full-rank binary affine map; the body is the image
of $x$. The receiver decrypts the description and inverts the map on its image. A whole superposition
encrypted on one tape therefore shares a header. The proof must account for every subsequent use of
that header with the same local map.

Inside the header, two slots mask the same description with independent pads. One secret selector specifies
the slot the receiver can always open. A second recovery method checks both slots together when the tag and
norm permit. In the proof, a replacement decoder for undisclosed users opens both slots by auxiliary prefix
data. It lets the reduction issue authenticated tags under a hidden secret. When an issued tag verifies, the
affine term in its joint recovery equation vanishes, and a change of the unselected slot hides its pad. One
can then change which of the two descriptions that slot masks. At the middle experiment each user has a
random orientation of the two descriptions.

\paragraph{Local notation.}
Parentheses denote equations, \S\ denotes a section. Here $L$ rounds the dimension, not the periodic
cost $L(x)$; $l$ is a moment order, $\ell$ a width, $j_0$ counts groups rather than pad bits.
The loss $K=32$ is distinct from the stacked digits $K$ of \eqref{eq:8} (blocks $K_{i,\lambda}$,
bound $K_*$) and the raw string $K$ of \eqref{eq:17}. Masks $R_i$ give the lift $R$ with cutoff
$R_*$; $R$ in \eqref{eq:17} is a tape. The salt $\alpha$ is not the slot distance $\alpha$;
$T_0$ is a trapdoor, $T_0'$ a root-switch cost. Here $X=2^D$, not the random path in \eqref{eq:S3}.

\subsection*{Why the parameters work together}

\begin{enumerate}
\item A binary tree with fresh independent salts commits to the planned verification keys. At the root of a
subtree with no planned challenge the type bit is reversed, so a path entering it yields a collision. The real
public root has this latter form. Its uniform salt hides the change of inputs even given all planned keys.
\item Small affine integer equations with carries check the path. A binary code recovers both secrets from
a failed group. Authentication now costs only a signed binary difference of norm at most $\sqrt H$,
whereas the private lift must still accommodate all row programs.
\item Moments of order proportional to $D=nw$ set the prefix entropy needed for the norm check.
A vector tail bound controls the slot displacement.
\item Interference corrects for uniform passes. Each test bounds the cost of genuine misses separately,
using query weights under an independent prefix.
\end{enumerate}

\section{Parameters and elementary estimates}

Write $\log$ for base two, $\operatorname{cl}(x)=\lceil\log x\rceil$,
$\operatorname{up}(x)=2^{\operatorname{cl}(x)}$ and $s(x)=\lceil\sqrt{x}\rceil$. All lengths below are
integers. For $n\ge2$ let
\[
 k=\max(4,\operatorname{cl}(n)),\quad L=2^k,\quad J=k^2,\quad
 r=8J,\qquad 1\le T_e\le L^2,\quad T_e\in\mathbb Z.
\]
For a fixed polynomial-time function $T_e$ of $n$, the successive trials $w=\max(64,2k),\max(64,2k)+1,\ldots$ give
\[
\begin{aligned}
 q&=2^w,& \Delta&=q/2+1,&D&=nw,&X&=2^D,\\
 d&=n+1,&v&=2d,&v'&=\operatorname{up}(v),&g_0&=dw,\\
 l&=32D,&a_0&=g_0+1024Dw,&m&=a_0+g_0+1,&M_0&=2m,\\
 \Lambda&=vwD,&h&=rD,&p&=h+64D,&H&=1+2h+p.
\end{aligned}
\]
Here $J$ is the tree depth, $p$ is the salt length and $r$ is the number of hash blocks. Define
\[
\begin{aligned}
 U_*&=s(H),& B&=2+H+2w,\qquad u=\operatorname{cl}(B+1),\\
 G&=2Jh,& c_{\rm mod}&=(J+1)rn,\qquad c=G+c_{\rm mod}w,\\
 b&=J+2Jh+(J+1)p+2G+c_{\rm mod}wu,
 & j_0&=\lceil c/v'\rceil,\\
 f_c&=\operatorname{up}(\operatorname{cl}(4v')),& l_c&=4v'f_c,\qquad o=j_0 l_c w .
\end{aligned} \tag{3}\label{eq:3}
\]
Thus $G$ counts AND gates, $b$ counts hidden bits, $c$ counts affine equations, and $o$ is the number of
residues in a joint word. Put
\[
\begin{aligned}
 B_0&=(n+1)bw+D+h,&P_0&=4(\Lambda+o+B_0+l),\\
 f_s&=\operatorname{up}(\max\{w,\operatorname{cl}(bvo)\}),&
 K_*&=32s(bwP_0),\qquad R_*=32K_*s(M_0+o+l),\\
 C&=\operatorname{up}(1024 w s(mT_e)),&
 E&=\operatorname{up}(R_* C),\\
 u_j&=8(16D+j),& \nu_j&=u_j+j-1\quad(j\ge1),\qquad \delta=\tfrac12 X^{-32}.
\end{aligned}
\]
The search terminates at the first trial satisfying
\[
\begin{aligned}
 q&\ge64\max\big\{T_e+1,(m+1)(C+T_e),8BC,2U_*s(T_eD),\\
 &\hspace{36mm} E+R_*C\,s(M_0/v')\big\},\\
 (a_0-g_0-2l)/2&\ge64D+\operatorname{cl}(8\Lambda)+l\operatorname{cl}(o M_0\Lambda^2 b^2),\\
 X&\ge\max\{J,r,g_0,m,M_0,p,h,H,b,c,o,\Lambda,P_0\},\\
 6w&>8\operatorname{cl}(2T_e+1).
\end{aligned} \tag{4}\label{eq:4}
\]
Rational arguments to $s$ may first be rounded up. In particular $D\ge128$, $J\le D$ and $P_0\ge128D$.

\noindent\textbf{Termination and degree.} For fixed $n$, the dimensions are polynomially bounded in $w$. In
the second test the left side grows as $Dw$ and the right side as $O(D\log w)$ for fixed $n$. For $2k\le
w\le5k$ and large $n$, suppressing only powers of $k$, we have
\[
\begin{array}{c|l}
 \text{upper order}&\text{quantities}\\ \hline
 1&J,r,f_c,f_s,j_0,u\\
 n^{1/2}&U_*\\
 n& d,v',D,m,p,h,H,B,b,c,o\\
 n^{3/2}&K_*\\
 n^2&\Lambda,B_0,P_0,R_* .
\end{array}
\]
In particular $\log(oM_0\Lambda^2b^2)\le8\log n+O(\log k)$, which proves the second test eventually
throughout that range. Also $C=\widetilde O(\sqrt{nT_e})$. The first right side is $\widetilde
O(n^{5/2}\sqrt{T_e})$ uniformly there. Thus $w=\lceil(5\log n+\log T_e)/2\rceil+C_1\operatorname{cl}(k)$
works eventually for a sufficiently large absolute $C_1$. The trial also passes the stretch requirement
since $6w-8\operatorname{cl}(2T_e+1)\ge 15\log n-5\log T_e-O(1)\ge5\log n-O(1)$. This proves the upper
bounds in Table~\ref{tab:profiles} and polynomial time for the search. The additional term $mT_e$ fits since
$T_e=O(n^2)$. The modulus search is for the upper bound only.

\subsection{Distributions and conventions}

\noindent\textbf{Plain decision LWE.} With a uniform $s\times n$ matrix $W$ over $\mathbb Z_q$, the genuine
response is $y=W\omega+e$ for one uniform secret and independent errors of law $\chi={\rm Bin}(2T_e,1/2)-T_e$.
The alternative is a uniform vector independent of the matrix. We assume quantum hardness for polynomial row counts. In
particular, at $T_e=1$ this is a separate hypothesis about ternary errors with the sample count of
Section~8, not a consequence of binary-secret LWE~\cite{BLPRS} or of a small-error theorem with restricted
sample count~\cite{MPsmall}. The modulus is polynomial. We use the same adversary model on both sides of the
reduction. A uniform hardness assumption covers uniform quantum polynomial time (QPT) machines with
efficiently preparable inputs. A claim allowing arbitrary advice requires the corresponding hardness
assumption with that advice. All state comparisons themselves allow arbitrary independent references. We use
unsigned representatives for binary expansions, little-endian bits, row order for matrix serialization,
centered representatives in $[-q/2,q/2)$ for magnitudes, and $\mathcal I_c=[-c,c)\cap\mathbb Z$. Unspecified
matrix operations are modulo $q$. All real tape draws use exact fair bits. All unspecified fresh draws are
mutually independent. Unsubscripted matrix norms are Euclidean operator norms. Computations over $\mathbb
F_2$ are identified explicitly. We use exact reversible classical gates, Hadamards and their controlled
versions, computational-basis measurements and independent fair coins.

We distinguish classical data changes from coherent changes on a query subspace.

\begin{itemize}
\item For a uniform $v$-by-$l$ matrix $M$ and independent uniform binary column $x$, the mean total
variation (TV) of $Mx$ from uniform given $M$ is at most $\frac12\sqrt{q^v2^{-l}}$. Two distinct binary
vectors differ in a unit coordinate, so the expected collision probability is $2^{-l}+(1-2^{-l})q^{-v}$.
Subtract $q^{-v}$, use Cauchy--Schwarz on deviations and then Jensen. For several independent columns given
a matrix, sum the distances. In particular $l\ge vw+64D$ gives cost at most $\delta$.
\item On disjoint blocks of the same decision input, add $W_{\rm block}v_i$ to the responses with
independent uniform shifts per user, reused for that user's blocks. Given $\omega$, the effective secrets
$\omega+v_i$ are independent uniform with law independent of $\omega$. Uniform responses stay independent
uniform. Fresh rows can be allocated adaptively. The verification tests in \S~6 use unshifted responses.
\item Trace distance is half trace norm. Diagonalizing a Hermitian difference of trace zero shows it is the
maximum acceptance gap over effects between zero and identity. Pulling back effects proves contraction by
channels. Orthogonal classical blocks add in trace norm. A change of classical data by TV $\epsilon$ thus
costs at most $\epsilon$ under any common continuation. Purify inputs and keep private copies of measured
classical outcomes in dilations. For normalized vectors the trace distance of pure states is at most their
Euclidean distance, by writing the projector difference as two outer products. A pair of isometries agreeing
off a basis subspace of input weight $p'$ changes a vector by at most $2\sqrt{p'}$. For a sequence of
queries telescope with a \textbf{reference prefix} before the changed query and a common suffix. Average
using Jensen. A classical adaptive schedule can be grouped into channels up to the next relevant call and
padded with inactive calls. A branch that halts keeps its result.
\item A binary $a$-by-$b'$ Toeplitz matrix uses $a+b'-1$ fair diagonal bits in increasing row-minus-column
order. For a nonzero binary vector the first nonzero column exposes a new independent diagonal bit in each
successive output row, with later columns using smaller indices. The output is uniform. With an independent
uniform offset the images of any two distinct inputs are independent uniform. All Toeplitz computations are
binary.
\end{itemize}

Round a residue to one on the unsigned interval $[q/4,3q/4)$ and to zero elsewhere. Triangular noise of
scale $A$ is a difference of two independent uniforms in $[0,A)\cap\mathbb Z$. In loop nests use increasing
indices, and for tuples use the listed order. The stacked binary expansion $[Z]$ of a $j$-row matrix is
taken down each column, with $G_j=I_j\otimes(1,2,\ldots,2^{w-1})$ so $G_j[Z]=Z$.

For a vector $e$ of independent errors and fixed nonzero real vector $v_0$,
\[
 \Pr(|v_0^\top e|\ge z)\le 2\exp(-z^2/(T_e\|v_0\|_2^2)).
\]
Indeed the moment generating function of one error is $\cosh(\lambda/2)^{2T_e}\le\exp(T_e\lambda^2/4)$.
Multiply and optimize. A $1/2$-net of the unit sphere in dimension $m'$ has size at most $5^{m'}$ by packing
disjoint radius-$1/4$ balls. If $\|e\|_2>16s(m'T_e)$, some net projection exceeds $8s(m'T_e)$ in magnitude.
Thus the probability is at most $2\cdot5^{m'}e^{-64m'}\le X^{-128}$ when $m'\ge 65D$.

\section{Inner scheme}

The inner game takes a classical pair $(i,\mu_0,\mu_1)$ of equal positive width and returns an encryption of
$\mu_e$ for the global bit $e$. It logs the \textbf{exact} receiver-ciphertext pair. Equation \eqref{eq:2}
rejects precisely the logged pairs in addition to ordinary failures. All other interfaces follow \S~1.

\subsection{Slots and hashes}

We use the gadget trapdoor form of Micciancio and Peikert~\cite{MPtrap}. A fair selector $\sigma$ determines
the slot with a certified prefix. In slot $\sigma$ this prefix is
\[
 S_\sigma=[W\mid G_d-WT_0]
\]
with $W$ uniform $d\times a_0$ and $T_0$ independent uniform binary $a_0\times g_0$. The other prefix is
independent uniform with the same shape. For each $j=0,1$ choose independent uniform binary $r_j$ of length
$m-1$ and put
\[
 A_j=[S_j\mid u_d-S_jr_j],\qquad v_j=(r_j,1),\qquad
 A_jv_j=u_d,\qquad A=\operatorname{diag}(A_0,A_1),
\]
where $u_d$ is the last unit vector. Erase $T_0,r_{1-\sigma}$. The certified prefix with $T_0$ hidden costs
at most $g_0\delta$ to change to uniform. With the vector hidden, the last column on a uniform prefix costs
at most $\delta$ to change to uniform. Put $\alpha=(g_0+1)\delta$. These estimates use \S~2.1 with $a_0\ge
g_0+64D$ and $m-1\ge g_0+64D$, respectively. For the last step the hidden binary vector has independent
entries even after replacing its prefix.

A certified prefix has rank $d$ modulo two since its columns generate $G_d$. In a word $S_j^\top s_j+e$ with
$|e_i|<C$, adding $T_0^\top$ times its first part to the second gives $G_d^\top s_j$ with errors at most
$(a_0+1)C<q/4$. At the highest power of two round to get the low bit of each coordinate. At the next power
subtract the known low-bit contribution and round again. This recovers all bits and proves uniqueness. In
particular a prefix word itself in the error box forces $s_j=0$ whenever it has a valid explanation.

For hashing we sample independent uniform matrices $M_s\in\mathbb Z_q^{n\times H}$ for $1\le s\le r$. For $H$-bit inputs define
\[
  \mathsf H(x)=\operatorname{bits}(M_1x)\|\cdots\|\operatorname{bits}(M_rx).
\]
Fixed-size inputs shorter
than $H$ use right zero padding. For arbitrary strings append one and the minimum number of zeros to fill
blocks of $H-h-1$ bits. Starting with digest zero, hash the previous digest, a first-block flag and the next
block. Call the result $\mathsf H^*$. Equal final digests of distinct strings yield a base collision by
tracing equal final inputs backwards. The flag forces equal block counts if no different inputs occur, and
the padding is injective. A base collision gives one common nonzero signed difference annihilated by
\textbf{every} $M_s$.

An ephemeral verification key $V$ lists the $2h$ digests of fresh independent uniform $H$-bit strings
$X_{a,c}$, for $a=1,\ldots,h$, $c=0,1$. Sign a body by sending the $h$ strings picked by the corresponding
bits of $\mathsf H^*(\mathrm{body})$. Verification checks lengths and hashes.

\subsection{Salted labels}

An internal label above a pair of $h$-bit child labels $L_0,L_1$ is
\[
 \mathsf H(1\|L_0\|L_1\|\alpha).
\]
A leaf with verification key $V$ has label
\[
 \mathsf H(0\|\mathsf H^*(V)\|0^h\|\alpha). \tag{5}\label{eq:5}
\]
Every salt $\alpha$ has $p$ bits. At depth $d'$ in a tree of depth $J$ let $t_{d'}=\mathbf1_{d'<J}$. A dummy
label at that position is $\mathsf H((1-t_{d'})\|0^{2h}\|\alpha)$. It commits to an input of the opposite
type. The true key generator draws one uniform salt, publishes a dummy label $U_{\rm root}$ at depth zero
and erases that salt. The proof can keep the salt. Real encryption needs no authentication path.

\subsection{Affine verification on bits}

In order, a path has $J$ direction bits, $J$ ordered pairs of $h$-bit child labels, and $J+1$ salts. Follow
the path from the public root. At depth $i<J$ require the internal hash on the supplied pair and salt to
equal the target label at this depth. The next target is the child indexed by the direction bit, zero for
left. At depth $J$ require \eqref{eq:5} to equal the target. Append gate bits and carries in the following
order.

\begin{itemize}
\item For each internal depth and bit position, compute two ANDs in left-to-right order. The left child bit
is ANDed with the complemented direction and the right one with the direction. The target bit is the sum of
these mutually exclusive outputs. For every AND of two literals $a_1,a_2$ append output $z$ and slack $z'$
with integer equation $a_1+a_2-2z-z'=0$. This forces $z=a_1a_2$ and fixes the slack.
\item Each depth contributes $rn$ modular rows, ordered by depth, copy and matrix row. Expand target words in binary
with the indicated sums for nonroot targets. Collect constants, including the public digest of $V$ at the
leaf. Reduce coefficients to unsigned residues. Each row has at most $B$ terms, since there are at most $H$
input bits and $2w$ terms for the target word.
\item Write the modular row as $\sum_i a_i x_i=0\bmod q$, including any constant with $x_i=1$. Append $w$
carries of $u$ bits per row in low-plane order. With $d_0=0$ require over the integers
\[
             d_j+\sum_i {\rm bit}_j(a_i)x_i-2d_{j+1}=0,\qquad 0\le j<w .
\]
A valid row forces successive integer divisions with all carries at most $B$. The last carry need not
vanish. Weighted summation proves the converse.
\end{itemize}

Order the $G$ gate equations followed by the $c_{\rm mod}w$ carry equations. Pad with zeros to $j_0v'$
entries. Their left sides $a(\pi)$ are affine integer forms in the $b$ path bits and vanish exactly on valid
augmented paths. Every entry has magnitude at most $8B$ on all bit strings since $2^u\le2B$. The only
dependence on $V$ is through its $h$-bit digest. Counting gates, bits and rows gives \eqref{eq:3}.

\subsection{Public projections of the tag secret}

The receiver samples $\theta\gets\mathbb Z_q^n$ and writes $\xi={\rm bits}(\theta)$. On a tag $(V,U,y)$, with $U$ of size $b\times
n$ and $y$ of length $b$, put $\pi={\rm round}(y-U\theta)$ componentwise. Call a tag exceptional when
$a(\pi)=0$.

For $i=1,\ldots,D$ take $R_i$ of size $M_0\times vw$, each entry an independent difference of two fair bits.
Publish
\[
                         Y_i=AR_i+\xi_i G_v . \tag{6}\label{eq:6}
\]
Publish $D$ independent polynomial seeds (\S~3.6). With the root label from \S~3.2 the public key
is $(A_0,A_1,(M_s)_s,U_{\rm root},(Y_i)_i,\text{seeds})$. The
secret key is its public copy, $\sigma,r_\sigma,\theta,(R_i)_i$. Encode each ternary entry by its value plus
one in two bits. No erased data are stored. Check key syntax, ternary membership, the retained equation and
\eqref{eq:6} before decryption. No hidden certification is required by this check.

Serialize tuples in displayed order without separators, indexed lists in increasing lexicographic order
(including $(a,c)$ in $V$), matrices by rows and residues in exactly $w$ little-endian bits. Append
zeros to the public serialization to length $2^\tau$, $\tau=\lceil\log l_{\rm pk}\rceil$, for lookup
only. Include a uniform $\tau$-bit index, starting at zero, and its bit in every body. Check against
the stored copy without assuming binding. Bad lengths, reserved codes (including ternary $11$) and
failed checks give the unique failure answer. Syntax checks do not certify honest key generation.

\subsection{Binary matrices and a code}

For every field degree used below, a power of two, use this deterministic binary tower. Start with $\mathbb
F_2$ and trace-one element $a=1$. Adjoin a root $z$ of $X^2+X+a$ and take $az$ as the next trace-one
element. The polynomial has no root in the old field because $x^2+x$ has absolute trace zero. The two
conjugates of $z$ sum to one, so the new absolute trace of $az$ is the old absolute trace of $a$. Here the
absolute trace on degree $f$ is $\sum_{j=0}^{f-1}x^{2^j}$. Pairing the terms separated by the old degree
gives the trace of the sum of the two conjugates. The old basis followed by its multiples by $z$
gives explicit polynomial-time arithmetic, including at degree $v'$. Enumerate field points by the
unsigned little-endian integer of their basis coefficients, starting at zero. List polynomial
coefficients by increasing degree. In \S~3.6 use the zero-based rank of the triple as the point index.

For a block $a_{\rm grp}\in\mathbb Z^{v'}$ of the equation vector use the \textbf{integer} matrix
\[
      L(a_{\rm grp})=\sum_i (a_{\rm grp})_i L_i
\]
where $L_i$ is the binary multiplication matrix of basis element $i$ in $\mathbb F_{2^{v'}}$, lifted
entrywise to integers. If $a_{\rm grp}\ne0$ and $2^\gamma$ is the largest common power of two dividing its
entries, then $L(a_{\rm grp})/2^\gamma$ is invertible modulo two, hence modulo every power of two by its odd
determinant. Indeed modulo two the divided matrix represents multiplication by the field element whose basis
coefficients are the divided entries reduced modulo two. That element is nonzero. Also $2^\gamma\le 8B$.

Define a binary generator $D_c$ of size $v'\times l_c$. Its transposed action on $v'$ bits uses them as
coefficients of a polynomial of degree below $v'$ over $\mathbb F_{2^{f_c}}$, evaluates at the first $4v'$
distinct field elements in binary order, then writes the symbols as bits. This is binary linear. It corrects
up to $v'$ erroneous \textbf{bits}, since at most that many symbols are then in error. In detail, solve for
a monic degree-$v'$ polynomial $P_1$ and $P_2$ of degree below $2v'$ satisfying $P_2(x)=P_1(x)y_x$ at all
received points. A solution exists by including all error locations as roots of $P_1$ and filling its
degree. At least $3v'$ good points force $P_2=P_1 P_{\rm sent}$ by the degree bound. Divide and check the
coefficient and error conditions. Throughout, scan columns left to right, take the first available
nonzero (over the ring, unit) pivot row and set free variables to zero. Break nearest-multiple ties
toward the smaller integer before reduction. Reject inconsistent systems and failed divisions.

Let $J_v$ be the $v'\times v$ zero-padding map. For each group form the $v\times l_c w$ matrix
\[
                   J_v^\top L(a_{\rm grp})D_c G_{l_c}
\]
modulo $q$, and concatenate the groups horizontally. Denote the result by
\[
             B(\pi)=B^{(0)}+\sum_{\lambda=1}^b \pi_\lambda B^{(\lambda)} .
\]
The affine expansion follows from \S~3.3. When all equations vanish this gives $B(\pi)=0$. These matrices
have $v$ rows and $o$ columns. Binary matrices in this formula are lifted to residues before multiplication.

\subsection{Evaluation}

Each layer $i=1,\ldots,D$ has its own public seed of $2P_0 f_s$ bits. Interpret it as the coefficients of a
uniform polynomial of degree below $2P_0$ over $\mathbb F_{2^{f_s}}$. At the distinct field points indexed
in lexicographic order by
$(\lambda,\text{row},\text{column})\in\{1,\dots,b\}\times\{1,\dots,v\}\times\{1,\dots,o\}$ take the first
$w$ bits of its value. Denote the resulting $v\times o$ shift for bit $\lambda$ by $Z_{i,\lambda}^{\rm sh}$.
Up to $2P_0$ distinct values within a layer are independent uniform, by polynomial interpolation. Reuse that
shift for every state of this bit at this layer.

For each $\lambda$ run a separate program. Start an accumulator at $y_\lambda$ and scan $\xi$ in fixed order
once, subtracting the corresponding weighted coefficient in $U$ when the bit is one. Its terminal rounded
bit is $\pi_\lambda$. The program has length $D$ and $q$ states per layer, all evaluated publicly from the
bottom up. The terminal value for rounded bit $b'$ is $b' B^{(\lambda)}$ with private lift zero. At
a read of bit $i$ with public children $Y^0,Y^1$ and lifts $R^0,R^1$, use
\[
 \begin{aligned}
 K_{i,\lambda}&=[Y^1-Y^0+Z_{i,\lambda}^{\rm sh}]-[Z_{i,\lambda}^{\rm sh}],\\
 Y&=Y^0+Y_i K_{i,\lambda},&
 R&=R^{\xi_i}+R_i K_{i,\lambda}.
 \end{aligned} \tag{7}\label{eq:7}
\]
Differences of digits and the private recursion use integers. The public recursion uses residues. Add
$B^{(0)}$ to the sum of the public start values. Let $K$ stack in layer order the sums over $\lambda$ of the
matrices in \eqref{eq:7} \textbf{at the states on the selected paths}. Put $\mathcal B=[R_1|\cdots|R_D]$.
The joint public result and private lift satisfy
\[
         R=\mathcal B K,\qquad Y=AR+B(\pi)\pmod q,\qquad
         K\in[-b,b]^{\Lambda\times o}. \tag{8}\label{eq:8}
\]
Indeed $G_vK_{i,\lambda}=Y^1-Y^0$, so \eqref{eq:6} selects the correct child plus the indicated mask. Only
one path per bit contributes to the lift. The public calculation does not read $\xi$. The private
calculation can replay the selected states after computing the public tables. Each algorithm runs in
polynomial time, as $q$ itself is polynomial.

\subsection{Recovering two secrets}

Suppose $a(\pi)\ne0$, both slot matrices have full row rank modulo two, and the Euclidean operator norm
$\|R\|\le R_*$. This norm comparison is exact in polynomial time by positive semidefiniteness of $R_*^2
I-R^\top R$ over the rationals, for example by symmetric elimination with zero-pivot checks. For a stacked
secret $s=(s_0;s_1)$, consider
\[
        c_{\rm dat}=A^\top s+e,\qquad h_0=Y^\top s+\zeta,
        \qquad |e_i|<C,\quad |\zeta_i|<E.
\]
The first nonzero group of the affine checks singles out the following block of $h_0-R^\top c_{\rm dat}$:
\[
       G_{l_c}^\top D_c^\top z+\zeta_{\rm group}-(R^\top e)_{\rm group},
                 \qquad z=L(a_{\rm grp})^\top J_v s .
\]
At any fixed power plane there are at most $v'$ coordinates with total error of magnitude at least $q/4$.
Indeed $(q/4-E)\sqrt{v'}> R_* C\sqrt{M_0}$ by \eqref{eq:4}, while $\|R^\top e\|_2\le R_* C\sqrt{M_0}$.
Starting at the highest plane, subtract the contribution of the already known low bits of $z$ and round. At
each step the correct rounded string is the binary codeword for the next bit plane of $z$, except at those
at most $v'$ bad positions. Decode by \S~3.5. This recovers $z$ modulo $q$.

Require divisibility of $z$ by $2^\gamma$ and invert the transpose of $L(a_{\rm grp})/2^\gamma$ modulo
$q/2^\gamma$. This determines $J_v s$ modulo $q/2^\gamma$. If $\gamma>0$, take a lift $s'$ of its first $v$
coordinates. The residual $c_{\rm dat}-A^\top s'$ is a multiple of $q/2^\gamma$ plus error strictly below
$C<q/(2\cdot 2^\gamma)$. Round to the nearest multiple and solve for the missing high parts of $s$ using a
minor of $A$ with odd determinant modulo $2^\gamma$. This works since full row rank modulo two supplies that
minor. Elimination selects the first independent columns, and decryption checks all recovered residuals.
With the conventions of \S~3.5 this recovers every honest explanation satisfying the two boxes.

\subsection{Inner encryption and decryption}

At inner message width $\ell=j_{\rm in}\ge1$, encryption generates an independent uniform
$128D$-bit nonce, the position pair and one-time key of \S~3. It samples $U,y$ independently and uniformly,
evaluates $Y$ publicly and samples independent uniform strings $b_0,b_1$ of length $u_\ell=8(16D+\ell)$. For each
position, writing $b'_j$ for its current bit, draw fresh uniform $s_j\in\mathbb Z_q^d$, independent
triangular noises of scale $C$ in $e_j$ and of scale $E$ in $\zeta$, and transmit
\[
 c_j=A_j^\top s_j+e_j,\qquad z_j=u_d^\top s_j+\Delta b'_j,\qquad
 h_0=Y^\top(s_0;s_1)+\zeta . \tag{9}\label{eq:9}
\]
Here $e_j$ has $m$ coordinates and $\zeta$ has $o$. The tuple order is $c_0,z_0,c_1,z_1,h_0$ (here $c_j$
denotes a word). The independent uniform binary Toeplitz matrices $D_j$ of size $\ell\times u_\ell$
are encoded by their diagonals in increasing row-minus-column order. The masks give $p_j=\mu\oplus D_j b_j$ over
the binary field. The signed body consists of the nonce, the position pair, $1^\ell0$, $(V,U,y)$, all tuples, then
$(D_0,p_0,D_1,p_1)$. The openings follow. Parsing enforces the exact lengths and rejects noncanonical
encodings, truncation and extra bits.

Check key and body syntax, the position pair and the signature. On every repetition decode the retained bit
directly. If the first $m-1$ coordinates of $c_\sigma$ are all of magnitude below $C$, round $z_\sigma$
alone. Otherwise round $z_\sigma-v_\sigma^\top c_\sigma$. This gives candidate bits $\widehat b_\sigma$ and
plaintext $p_\sigma\oplus D_\sigma\widehat b_\sigma$.

After evaluating \eqref{eq:8}, the decoder relies solely on the common checks and direct answer if \textbf{any} condition holds:

\begin{itemize}
\item $a(\pi)=0$.
\item At least one slot lacks full row rank modulo two.
\item $\|R\|>R_*$.
\end{itemize}

Otherwise the decoder runs \S~3.7 on each repetition. It checks the two exact data boxes and joint box in
\eqref{eq:9}, and that $z_j-u_d^\top s_j$ is zero or $\Delta$. The recovered retained bits must agree with
the direct bits and both messages must equal the direct answer. Any failure causes rejection. The coherent
channel computes, XORs and uncomputes, including parsers and all controls.

\noindent\textbf{Perfect correctness.} For honestly generated keys and ciphertexts the zero-prefix case is justified by
\S~3.1. Otherwise $|v_\sigma^\top e_\sigma|\le mC$ and $1+mC<q/4$ handles the one-unit displacement of
$\Delta$. Thus the direct answer is always correct. When additional checks are made, all hypotheses of
\S~3.7 hold, so they succeed. This reasoning does not discard any key, public seed, path or noise tape.

The inner coin tape uses the nonce, position index, ephemeral strings, $U,y$, both bit strings, both
Toeplitz seeds, then per repetition $s_0,s_1,e_0,e_1,\zeta$, in that order. For each triangular coordinate
read the first uniform and then the second. This specifies one deterministic map at fixed coins.

\noindent\textbf{Canonical comparison.} With both prefixes certified, for a disclosed receiver always use
actual decryption. Otherwise use the same syntax, log, position and signature checks. For every tag recover
both secrets by the certified prefixes, checking both data boxes and the entire joint residual in \eqref{eq:9}, the bit encodings
and equality of the two plaintexts. This canonical answer needs neither selector, tag secret nor private
masks. At a nonexceptional tag with $\|R\|\le R_*$ both answers agree on every address. Acceptance by either
gives the residual boxes. Both slots have full rank and \S~3.1 fixes the two secrets uniquely, so \S~3.7 and
the retained decoder recover consistent values. This also proves agreement on rejection. The canonical check
omits tests of private key equations on undisclosed users. At the certified endpoints those equations hold
by generation.

\section{Controlling the private fallback}

An adaptive query can depend on the public projections of the private masks. We bound the digits for all
tags, then the private lift for a query chosen with those projections. For an $a_1\times a_2$ real matrix,
the Euclidean operator norm is at most twice the maximum absolute bilinear form on two $1/4$-nets of
the unit spheres of sizes at most $9^{a_1},9^{a_2}$. Maximal separated sets suffice: disjoint balls of
radius $1/8$ fit inside the ball of radius $9/8$, and approximating a maximizing pair loses at most half the norm.

\subsection{A bound for every public tag}

Fix all nonseed key fields first. With probability at least $1-2^{-P_0}$ over fresh independent seeds,
\[
                     \|K\|\le K_*\quad\text{for all tags and secrets}.
\]
Fix all nonseed public inputs to evaluation, including $Y_i$, the leaf digest, $U,y$ and the secret bits.
Fix unit vectors $z\in\mathbb R^\Lambda,x\in\mathbb R^o$. Expose layers from $D$ downwards. On entering
layer $i$, both children at every selected state are fixed, since they use deeper seeds only. The selected
state itself depends only on the scan inputs. For each triple $(\lambda,a_1,j)$ a single summand of $z^\top
Kx$ uses the $w$ digit differences of one uniform shift. It has mean zero by translation and magnitude
bounded by
\[
     A_{\lambda,i,a_1,j}=\sqrt w\,\|z_{i,a_1,\cdot}\|_2\, |x_j|.
\]
The sum of the squared bounds over all triples and layers is $bw$. The same seed shift is reused at other
states of a program. Only one state per layer is selected there.

Let the layer sum be $X_i$, with $\sigma_i^2$ the sum of its squared bounds. Zero-variance layers contribute
zero. Conditional moments through degree $2P_0$ coincide with those for independent shifts. For independent
centered summands in $[-A,A]$, the exponential moment at $\lambda'$ is at most $\exp((\lambda')^2 A^2/2)$ by
convexity and the series for $\cosh$. Multiplying and optimizing gives tail $2\exp(-z'^2/(2\sigma_i^2))$.
Integrating this tail for the independent variables and transferring \textbf{only the moments} gives
\[
 \mathbb E(|X_i|^{2j}\mid\text{deeper layers})\le 2(2\sigma_i^2)^j j!,
                         \qquad 1\le j\le P_0 .
\]
For analysis replace $X_i$ by zero when $|X_i|>4\sigma_i\sqrt{P_0}$, calling the result $X'_i$. By Markov at
$j=P_0$ the change probability is at most $4^{-P_0}$. At any $z'\le4\sigma_i\sqrt{P_0}$ take $j=\lfloor
z'^2/(16\sigma_i^2)\rfloor$ when positive. The tail is at most $2\cdot 8^{-j}\le4^{-j}$, and otherwise at
most one. Hence the conditional tail of $|X'_i|$ is at most $4\exp(-z'^2/(16\sigma_i^2))$ for all $z'\ge0$.
Integrating gives $\mathbb E[\exp((X'_i)^2/(32\sigma_i^2))\mid\text{deeper layers}]\le5$.

The inequality $\lambda' X'_i\le (X'_i)^2/(32\sigma_i^2)+8(\lambda')^2\sigma_i^2$ and iterated conditioning
give the exponential moment bound $5^D\exp(8(\lambda')^2bw)$ for the truncated sum. Optimizing and adding
back the truncations, the probability of absolute value above $16\sqrt{bwP_0}$ for the original form is at
most
\[
                  2\cdot5^D e^{-8P_0}+D4^{-P_0}.
\]
The nets and all possible $U,y$, leaf digests and secrets cost at most $9^{\Lambda+o}2^{B_0}\le2^{0.8P_0}$.
Their product with the preceding bound is at most $2^{-P_0}$, since $P_0\ge128$ and $D\le P_0/4$. This
proves the simultaneous bound. It is important here that the public seeds are drawn independently of all the
other key fields. No independence among the selected paths as the tag varies is needed.

\subsection{A query chosen using the public projections}

Work with certified slots in both branches, and their prefix tapes available privately. Fix a receiver.
Allow a choice of a tag or no tag by a channel using all public data, the certification tapes, the selector,
$\theta$, path data and other independent coins, but using $\mathcal B$ \textbf{only through the public
projections}. This includes a measured address marginal of a quantum query. Put $\delta_R=\tfrac12
2^{(g_0+2l-a_0)/2}\le\delta$. Then
\[
 \Pr[\text{a tag is chosen and }\|R\|>R_*]\le \epsilon_R
 :=2^{-P_0}+o\,16^{-l}
 +4\Lambda\delta_R\,(oM_0\Lambda^2 b^2)^{l}. \tag{10}\label{eq:10}
\]
By \eqref{eq:4} and $P_0\ge128D$, the three terms are at most $X^{-128},X^{-127},X^{-64}$, respectively.
Thus $\epsilon_R\le X^{-63}$.

With exponent $l=32D$, we can bound the trace expansion one monomial at a time.
For \textbf{any fixed subset of at most $2l$ entries} of $\mathcal B$, the law
of the public projections together with those entries and the other generating data indicated above is
within $2\Lambda\delta_R$ of making the projections independent uniform. Indeed in each row half of each
projection column use the first $a_0$ positions corresponding to the independent uniform prefix block $W$.
Fix the second Bernoulli bits, the indicated entries' underlying bits, and all contributions outside the
remaining independent first bits. At least $a_0-2l\ge g_0+64D$ bits remain, yielding the stated $\delta_R$.
Section~2.1 applies to the corresponding submatrix of $W$. We sum conditional distances over the $2\Lambda$
halves. All conditional translations may depend on $W$. The estimate averages over its original draw. It
permits the original prefix tapes. Any subsequent processing is applied to whichever projection arrays are
sampled in that experiment. Taking the empty subset gives
\[
                   \beta=2\Lambda\delta_R
\]
for the public marginal. Consequently resampling the subset independently while keeping the genuine public
marginal costs at most $4\Lambda\delta_R$ by comparison through uniform. These estimates do not assert
independence of the whole private matrix given its image.

For the analysis, $K=0$ if there is no choice or $\|K\|>K_*$. The latter case costs at most $2^{-P_0}$ by
\S~4.1. For an independent copy $\mathcal B'$ and fixed capped $K$, write $\mathsf T=\mathcal B' K$. Each
unit bilinear form is a sum of independent centered bounded variables with squared bounds summing to at most
$K_*^2$. The nets give
\[
 \Pr[\|\mathsf T\|>z'K_*]\le2\cdot9^{M_0+o}\exp(-z'^2/8).
\]
Thus $\|\mathsf T\|^2/(8K_*^2)$ is stochastically bounded by $4(M_0+o)$ plus a mean-one exponential. By the
triangle inequality in $L^l$ and $(l!)^{1/l}\le l$,
\[
 \mathbb E\,{\rm tr}((\mathsf T^\top\mathsf T)^l)
 \le o\,(32 K_*^2(M_0+o+l))^l .
\]
For $\mathcal B$ itself, expand this trace as a sum of at most $o^l M_0^l\Lambda^{2l}$ monomials in its
entries. Each monomial fixes its own set of at most $2l$ positions before exposure; the set is not
chosen from the image. Its coefficient is a function of public data and the
chosen tag, bounded by $b^{2l}$. The monomial in ternary entries has magnitude at most one. For a signed
function bounded by one the difference of expectations costs twice the total variation. Therefore the extra
expectation is at most $8\Lambda\delta_R(oM_0\Lambda^2 b^2)^l$. Divide by $R_*^{2l}\ge2$ and use that the
trace dominates $\|\mathcal B K\|^{2l}$. The independent term divided by $R_*^{2l}$ is at most $o16^{-l}$.
This proves \eqref{eq:10}, including for adaptively chosen inputs. Replacing every private entry at once
without the low-degree expansion would not justify this step.

\noindent\textbf{Before disclosure.} At any ordinal decryption call of a canonical prefix, the expected
input weight on undisclosed receivers failing the norm check is at most $N\epsilon_R$. For each receiver
stop without a choice if that key would first be disclosed. On contributing histories the entire channel
uses its masks only through the public images, as does the tag sampler in \S~5. Summing
\eqref{eq:10} for the basis-address marginals gives the bound. After disclosure there is no change of
decoder at that receiver. This killed ordinal prefix differs from the union over potential issued tags
with actual decryption in \S~7.2. Neither conditions on reaching a tag or measures the submitted address.

\section{Issuing paths and bounding unfiltered addresses}

\subsection{The plan}

The plan fixes independent one-time keys for each user's first $Q$ leaves in binary order. A
receiver uses the next planned leaf on every legal challenge. At a planned leaf use its actual key in
\eqref{eq:5}. At any vertex strictly above a planned leaf use the internal input of \S~3.2 on the two child
labels. At a maximal subtree containing no planned leaf use just one dummy label at its top. All these
positions have independent uniform salts. If $Q=0$ there is only a dummy root. It suffices to construct at
most $1+2JQ$ vertices per receiver, with their true hash inputs. Equal digests never merge positions. No
plan is included in a disclosure.

In the no-plan experiment keep the erased salt of the dummy root for simulation. In the plan experiment
replace the public root at key generation by the planned root. \textbf{With uniform tags} the only
additional use of the plan is the predetermined one-time keys, including their signing strings. The two
experiments' accessible data differ in TV by at most
\[
                           T_0'=2N\delta .
\]
To prove this, presample the same one-time keys and the rest of the plan on both sides. A planned or dummy
root has an independent fresh salt. Given the matrices and everything below it, the root is a translation of
the image of that salt under the stacked $rn$-by-$p$ salt submatrix of the $M_s$. The translation can depend
on all those matrices. It does not change distance to uniform. Averaging over the matrices in their original
law gives $\delta$ by \S~2.1 since $p=h+64D$. Both sides thus compare to uniform before the same
postprocessing, including the public key position bit, signatures, remaining keys and queries. No
other salt or path enters the accessible process at this step. In particular the two sides do not reveal
their root preimages.

\subsection{Issuance}

At a planned challenge the private path $\pi_0$ consists of the true directions, pairs, salts and forced
auxiliary bits. Record the exact signed ciphertext at the issued leaf. In the issued-tag experiment use
\[
             y=U\theta+\epsilon+(q/2)\pi_0,\qquad
             \epsilon\gets\chi^b . \tag{11}\label{eq:11}
\]
Here $U$ is fresh uniform. Rounding gives exactly $\pi_0$. We also use versions with uniform responses or an
independent tag secret. There is no issuance failure. In the no-plan experiment there are no issued leaves
even when there are real challenges.

\subsection{Reversible classification}

Compare canonical and actual decryption with both prefixes certified, on uniform tags without a plan or on
\eqref{eq:11} with the original secret and plan. The two masks at an issued leaf may encode different
messages. Fix all classical data except the decision responses used in \S~6. Bypass undisclosed norm
failures, using actual answers there. On a remaining undisclosed exceptional address passing the common
checks and exact log exclusion perform these computations reversibly.

\begin{enumerate}
\item At the root the target is the true public label. Compare the queried hash input with the stored input
at that position. If different, the equal outputs give a base collision. Otherwise the vertex cannot be
dummy because the type bit would differ. At an internal vertex follow the query direction. Its target is
again the correct label. Continue to a difference or the leaf. In the no-plan case the root already gives a
collision.
\item Equal inputs at a planned leaf with a different verification key yield a base collision by tracing
$\mathsf H^*$ backwards. For an identical key at a leaf that has yet to be issued, compare the first
submitted signature opening with the true string for its index. If different this gives a collision. If
equal put the address in the set $\mathcal U$ of \S~5.4.
\item For an identical key at an issued leaf, compare with that leaf's signed ciphertext. A changed body
with equal digest gives a collision. If the digest changed, compare the submitted opening at the first
changed digest bit with the original unopened string. A difference gives a collision. Equality puts the
address in $\mathcal U$. For identical bodies a changed signature is necessary by the exact log rule, and
the first changed opening gives a collision.
\end{enumerate}

Every collision gives the common vector $v_s=x-x'\ne0$ in all $r$ blocks with $M_sv_s=0$, $\|v_s\|_2\le\sqrt
H\le U_*$. We call these addresses \textbf{filtered}. The comparisons are fixed and store no query information.
Addresses outside the bypass and the exceptional cases have a common answer by \S~3.8. Disclosed receivers
always use the actual channel.

\subsection{Weight of unfiltered addresses}

Include undisclosed norm failures in $\mathcal U$. At each ordinal call of a canonical prefix the expected
input weight of $\mathcal U$ is at most
\[
                    Z=N\epsilon_R+2NQh\,2^{h-H}.
\]
Section~4.2 gives the first term. For the rest we drop the norm restriction. Even with an entangled reference,
the computational-basis marginal gives this query's projector weight without an oracle measurement.

For any of the $2NQh$ planned signing strings, stop without a guess if that string would first be opened.
All steps producing the guess until then use this string only through its digest, including the entire tree,
public key, path tags, signing choices and canonical answers. The guess and choice of the relevant index in
steps 2 and 3 are determined before testing equality to that string. Given the other independent draws, for
each digest the guess probabilities summed over its preimages are at most one. A uniform $H$-bit string and
at most $2^h$ digest values give success probability at most $2^{h-H}$. This bound permits abstention. In
particular it remains valid for a planned leaf that has never been used. Duplicated key values require no
distinctness assumption. Summing gives the bound.

Let $O_0$ use actual answers on $\mathcal U$ and canonical answers elsewhere. With
$M=\operatorname{up}(\max(1,2T))$ padded inner calls the final gap between $O_0$ and canonical is at most
$2M\sqrt Z$ by telescoping with canonical prefixes. The bound includes the version with no issued paths. No
coherent address is measured by these oracles.

\section{A coherent comparison with two decision tests}

Uniform responses sometimes pass. The second test corrects for these passes without measuring the address.
Both tests transpose disjoint blocks of $NrH$ decision rows for all users' $M_s$ and simulate the rest
locally. For a filtered address $a$, let $P_y(a)$ mean that \textbf{all} the corresponding inner
products with the chosen response blocks lie in
\[
 \mathcal I_{b_*},\qquad b_*=q/8,\qquad
 \lambda_0=4^{-r}=2^{-16J},\qquad \tau_0=\sqrt{\lambda_0}=2^{-8J}.
\]
Only the address, current history and public or private simulation data select its relations. No decision
response enters this selection. Let $O_y$ act as actual on passing filtered addresses and as $O_0$
elsewhere. All are clean XOR maps.

For a fixed filtered address chosen independently of the supplied responses conditional on the matrices and
local coins, an LWE inner product reduces modulo $q$ to $v_s^\top e_s$. By \eqref{eq:4},
$b_*\ge16U_*s(T_eD)$. The probability of any miss is at most
\[
               \epsilon_L=2r\exp(-256D)\le X^{-128}
\]
by \S~2.1 and a union bound, including the half-open endpoint. No simultaneous assertion over all addresses
is needed.

For uniform $y$ each fixed filtered address passes with \textbf{exact} probability $\lambda_0$. In a block
let $c'$ be the gcd of $q$ and all entries of the nonzero vector. It is a power of two at most $U_*<b_*$ and
divides $b_*$. The inner product is uniform on the multiples of $c'$, of which $2b_*/c'$ out of $q/c'$ pass.
The blocks are disjoint and independent.

The correction needs a fresh register in the normalized uniform superposition of \textbf{all} auxiliary
response strings $y$ satisfying $P_y(a)$ at a filtered address, with no residual work registers. In each
used block the first coefficient of valuation $\log c'$ serves as pivot. Dividing the coefficients by $c'$
leaves an odd pivot modulo $q/c'$. All nonpivot entries remain uniform. The preparation allocates
$\log(2b_*/c')$ bits for the desired divided inner product in
$[-b_*/c',b_*/c')$ and $\log c'$ more for the high part of the pivot. Solve uniquely for its low part. This
is a bijection with an efficient inverse by recomputing the divided inner product. All other blocks are
uniform. Hadamards, reversible arithmetic and the inverse of the indexing map give positive equal amplitudes
and erase the index. The number of free bits is independent of the filtered address. On other addresses use
an ordinary uniform register. Variable wire positions can be permuted reversibly under the address controls.

\subsection{The telescoping identity}

Let $F_{\rm act},F_{\rm can},F_0$ be final one probabilities for actual, canonical and $O_0$ decryption.
Put $F_{\rm aux}=\mathbb E_y\Pr[\mathrm{output}=1\mid O_y\text{ throughout}]$, averaging over one
independent uniform string $y$ reused throughout the run. The prefixes below are the reference
prefixes in the two telescopes; $y_*$ denotes the supplied response.
\begin{center}\small
\begin{tabularx}{\linewidth}{@{}llYYl@{}}
\toprule
Test & Prefix & Supplied & Auxiliary & Suffix \\
\midrule
$D_1$ & actual (LWE) & $O_{y_*}$ throughout & none & $O_{y_*}$ \\
$D_2$ & $O_0$ & marker at one slot & one register $y$ & $O_y$ \\
\bottomrule
\end{tabularx}
\end{center}
The main test $D_1$ satisfies
\[
           |g(D_1)-(F_{\rm act}-F_{\rm aux})|\le 2M\sqrt{\epsilon_L}.
\]
At the LWE endpoint telescope with \textbf{actual prefixes} independent of the supplied responses given the
matrices. At each slot the expected weight of the miss projector is at most $\epsilon_L$ by summing over
basis addresses of that prefix. For subnormalized history blocks of trace $p_i$ and missed weight $w_i$, the
trace distance cost is bounded by $\sum_i 2\sqrt{p_iw_i}\le 2\sqrt{\sum_i w_i}$, then average by Jensen. The
common suffix may use the responses repeatedly. This argument never assumes that an adaptive prefix of the
controlled oracle is independent of them. The uniform endpoint is exact.

For the next test $D_2$ the supplied response is used at just one slot to set a private marker. The suffix
uses a different register of auxiliary responses. Define $g^\circ(D_2)$ by forcing its supplied-response
marker to indicate a pass on every filtered address in the LWE experiment alone. We prove
\[
     g^\circ(D_2)=\frac{1-\lambda_0}{8M\tau_0}(F_{\rm aux}-F_0),\qquad
     |g(D_2)-g^\circ(D_2)|\le 2\sqrt{\epsilon_L}. \tag{12}\label{eq:12}
\]

To prove \eqref{eq:12}, telescope $F_{\rm aux}-F_0$ using $O_0$ prefixes and $O_y$ suffixes. Fix a chosen
slot and a classical block of its prefix. Purify the subnormalized state there to $\psi$. Its law is
independent of both auxiliary and supplied responses conditional on the matrices. Pull the suffix acceptance
effect back to the instant after the slot, writing it $A_y$ with $0\preceq A_y\preceq1$. It includes every
adaptive future operation. Put $U=O_{\rm act}$, $V=O_0$, $W_y=O_y$ at the slot, and $P_y$ the diagonal
projector onto \textbf{filtered and passing} addresses. Then $W_y-V=(U-V)P_y$. The contribution of this
block to the telescope is
\[
 \mathbb E_y\operatorname{Re}
      \langle (W_y+V)\psi,\ A_y(U-V)P_y\psi\rangle . \tag{13}\label{eq:13}
\]
This follows by expanding the two probabilities. It uses no commutation of $A_y$ with the address.

\subsection{One implementation of the correction}

The test selects one of $M$ slots uniformly before the interaction and uses $V$ up to that slot. An inactive
slot gives a fair bit (zero signed contribution), completing required interactions without the responses.
At the slot, $y_*$ is the \textbf{supplied} response. Independent fair coins select $R'\in\{U,V\}$ and the rule
$L_y'\in\{W_y,V\}$ once for all $y$. Let
$\epsilon_{R'}=+1$ for $U$ and $-1$ for $V$.

Prepare a private plus qubit controlling these two branches on the same submitted query.

\begin{itemize}
\item In branch zero prepare flat auxiliary $y$, set a private marker to zero, and apply $L_y'$.
\item In branch one set the marker to zero exactly on filtered addresses passing $P_{y_*}$, and to one
otherwise. Prepare the auxiliary $y$ by the conditional preparation above on filtered addresses, flat
elsewhere. The branch then applies $R'$.
\end{itemize}

All scratch except the qubit, marker and $y$ is uncomputed. The XOR leaves the address unchanged, so any
predicate or pivot needed for erasure can be recomputed. Return the query systems. Run the same future
interaction on both branches, using $O_y$ on later calls controlled by the auxiliary register. Leave $y$,
marker and qubit untouched as targets. If the final bit of that interaction is zero, output a fair bit.
Otherwise measure the private qubit in the $X$ basis with eigenvalue $s'\in\{-1,1\}$ and output
$(1+\epsilon_{R'}s')/2$. This requires no controlled call to the adversary, no inverse call, and no
postselection. The extra marker and superposition belong only to this decision test.

For each auxiliary $y$ the marker-zero part in branch one has the flat amplitude multiplied by $P_y
P_{y_*}/\tau_0$ before $R'$. This is exactly the normalization of a subset of relative size $\lambda_0$. The
orthogonal marker-one part contributes zero to the $X$ expectation. Distinct auxiliary values do not
interfere on tracing their register. Thus, after subtracting the fair baseline, the output probability for
this slot and these two choices contributes
\[
 \frac{\epsilon_{R'}}{2\tau_0}\mathbb E_y\operatorname{Re}
       \langle L_y'\psi,\ A_y R'P_yP_{y_*}\psi\rangle .
\]

In the forced calculation the supplied projector is identity on the filtered subspace. Under uniform
supplied responses its mean there is $\lambda_0 I$. No other part of the test consults $y_*$. Subtracting,
averaging the two independent binary choices and then the slot gives the first assertion of \eqref{eq:12} by
\eqref{eq:13}. The suffix in \eqref{eq:13} depends on $y$ throughout. In the actual LWE calculation only the
marker can change. The prefix uses $V$ and is independent of $y_*$ conditional on the matrices. The single
changed isometry differs on expected input weight at most $\epsilon_L$. This proves the second assertion of
\eqref{eq:12} directly on normalized states, before taking any interference expectation.

Write $c_0=1-\lambda_0$. Since $c_0\ge1/2$ and $\tau_0\le1$, combining the two tests gives
\[
 \begin{aligned}
 &\left|c_0(F_{\rm act}-F_{\rm can})-c_0g(D_1)-8M\tau_0g(D_2)\right|\le c_0\eta_{\rm or},\\
 &\eta_{\rm or}=2M\sqrt Z+34M\sqrt{\epsilon_L}.
 \end{aligned} \tag{14}\label{eq:14}
\]
Here $2+16\tau_0/c_0\le34$. The coefficient $8M\tau_0$ is dyadic and will be used as a sampling weight. This
removes a term of order $M\sqrt{\lambda_0}$ that would exceed the final budget. The genuine-response miss
bound and unfiltered mass have separate proofs.

\section[Two changes of data]{T\kern0pt wo changes of data}

\subsection{From real challenges to issued paths}

Fix a global inner side $e\in\{0,1\}$. Certifying the other prefix at each receiver costs $Ng_0\delta$.
With tags still uniform, \eqref{eq:14} permits canonical decryption and \S~5.1 then permits the change to
planned roots and one-time keys at cost $T_0'$.

One test on $Qb$ rows changes uniform responses to \eqref{eq:11} with an independent tag secret
$\theta_i^{\rm tag}$ per receiver instead of $\theta_i$. Add $(q/2)\pi_0$ in both worlds;
$\epsilon$ is the fresh tag error on the structured side. Projections and disclosures use the original
$\theta_i$. Neither secret is the row secret $\omega_i$ of \eqref{eq:15}. The simulator knows all
disclosure keys and can implement the canonical channel.

Identifying the extra secrets with the originals requires a statistical comparison that respects disclosures.
On each side the public projections become independent uniform arrays at cost at most $N\beta$ by \S~4.2.
The masks retain their original conditional law given the arrays, key data and original secret, with a fixed convention on empty fibers.
This kernel compares joint laws; it is not an algorithm for sampling conditional masks. In these
intermediate games defer those conditional draws until disclosure. Before a first challenge or disclosure
for a receiver, its undisclosed channel reads neither secret nor private projection masks. At disclosure
choose its original secret and masks identically in both games and use the resulting actual channel
subsequently. At first challenge choose one uniform secret for all paths of that receiver. That receiver
cannot subsequently be disclosed. Thus the two intermediate games have identical accessible joint states by
induction even across coherent receiver queries. Restoring genuine projections gives total cost $2N\beta$.
Invoke \eqref{eq:14} again to return to actual decryption with issued tags.

\subsection{Changing the inactive slot}

To control translation of the joint word, the proof stops with output zero at any issued challenge with $\|R\|>R_*$. The scheme does not abort.
This costs at most $NQ\epsilon_R$ at the certified endpoint. Indeed presample possible tags by user and
local leaf, including the one-time verification key, independently of the private masks given the other
source data. A reached tag is one of those $NQ$ choices, even for an adaptive interaction with the actual
channel. Equation \eqref{eq:10} applies to each fixed possible tag without conditioning on reaching it. The
same bound holds when removing the abort at the other certified endpoint. The abort is efficiently recognizable from
the simulator's keys.

Replace the entire inactive matrix $A_{1-\sigma}$ by uniform for every receiver, dropping unused tapes, at
cost $N\alpha$. Generate all dependent data by their ordinary kernels. A single test using $Nm$ rows changes
these matrices to
\[
              A_j=\begin{bmatrix}
                     A'\\ \Delta^{-1}(\omega_i^\top A'+e_i^\top)
                   \end{bmatrix},\qquad j=1-\sigma,\quad
              A'\gets\mathbb Z_q^{n\times m},\quad e_i\gets\chi^m . \tag{15}\label{eq:15}
\]
The odd $\Delta$ is invertible. The test uses the shifts of \S~2.1. It knows the retained key, $\theta$ and
all masks, so it supplies actual decryption, the abort and full disclosures even when an inactive matrix
loses rank. It does not need the new secret or error. The abort remains in force across this change. In
particular \eqref{eq:10} is \textbf{never applied to \eqref{eq:15}}.

\subsection[Translation and extraction]{T\kern0pt ranslation and extraction}

For a triangular variable at scale $A$ the mass on $|j|<A$ is $(A-|j|)/A^2$. The squared $\ell_2$ distance
of its square-root mass function from a unit translate, on the integers, is
\[
 \frac{2}{A^2}\sum_{j=1}^A(\sqrt j-\sqrt{j-1})^2
          \le\frac{2(1+\ln A)}{A^2}.
\]
A translate by $z$ costs at most $|z|$ times the unit distance in norm by telescoping. For products, the
squared distances sum as upper bounds since square-root affinities multiply and lie in $[0,1]$. Total
variation is at most this square-root-vector distance by Cauchy--Schwarz. Reducing modulo $q$ costs nothing
further. For $A=C,E$, \eqref{eq:4} gives $\sqrt{2(1+\ln A)}\le 2w$.

With probability at least $1-\epsilon_{\rm slot}$, $\epsilon_{\rm slot}=NX^{-128}$, every vector $e_i$ in
\eqref{eq:15} has $\|e_i\|_2\le16s(mT_e)$ by \S~2.1. On that event fix the persistent keys including the
hidden data in \eqref{eq:15}, a surviving issued tag and the retained payload coins. Leave the inactive
bits, their fresh uniform secrets and data noises, the joint noises and the independent inactive Toeplitz
seed free. Compare one bit at its two values before hashing. In \eqref{eq:8} the affine term vanishes.
Put $v_{\rm loss}=(-\omega_i,\Delta)$ so $A_j^\top v_{\rm
loss}=e_i$ and $u_d^\top v_{\rm loss}=\Delta$. Changing an inactive bit from zero to one and translating its
uniform secret by $-v_{\rm loss}$ leaves $z_j$ unchanged. The compensating shifts needed in the two
independent noise vectors are $e_i$ and $R_{(j)}^\top e_i$, with $R_{(j)}$ the corresponding row block. The
total distance between observations at the two bit values, including the joint word, is at most
\[
       32w s(mT_e)\, (1/C+R_*/E)\le 1/16<1/4.
\]
The scale $C$ therefore pays for a Euclidean translation of the entire word, and $E$ for the operator norm
acting on it.

For an equiprobable bit the best average posterior guess has probability $(1+{\rm TV})/2\le5/8$, by summing
the pointwise larger masses. Under the fixed data the repetitions are independent. Maximizing the product
posterior and summing over observations gives expected maximum atom at most
$(5/8)^{u_\ell}\le2^{-u_\ell/2}$. For distinct binary inputs a random Toeplitz matrix gives a uniform output
difference. In row order the first nonzero column introduces a new diagonal and later columns use smaller
indices. Hence the average output collision probability on a posterior law is at most $2^{-\ell}$ plus the
input collision probability, which is at most its maximum atom. Subtract $2^{-\ell}$, apply Cauchy--Schwarz
and average by Jensen. The inactive pad, jointly with seed and observations, is within
\[
                   \tfrac12\sqrt{2^\ell 2^{-u_\ell/2}}\le\delta
\]
of an independent uniform pad. Here $\ell$ denotes the inner width, with $\ell-u_\ell/2\le-64D$.

Changing every inactive mask from the global-side message to the opposite message thus costs at most
$\epsilon_{\rm slot}+2Q\delta$, going through uniform. At each common classical history the fresh payload
draws are independent of the adversary's residual state. Signing and logging are common postprocessing, and
no discarded payload coins are later disclosed. The fixed-data bound can be applied at each call and
telescoped by contractivity. The bad persistent key event is charged just once.

A second test reverses \eqref{eq:15}. Restoring certified inactive matrices costs $N\alpha$ and removing
the norm abort costs $NQ\epsilon_R$. Only at this point does the third application of \eqref{eq:14} give
canonical decryption with mixed challenges.

\section{Inner conclusion}

For each receiver the slot holding $\mu_0$ now has index $\sigma\oplus e$. We can draw both certified slots
and both tapes for each mixed ciphertext in public order, signing the body with its actual masks.
The public data, the path sampler and canonical queries on undisclosed users are independent of the selector.
We can therefore defer the choice to the receiver's first disclosure or challenge. At disclosure we draw
a fair selector and retain it for later calls. A first challenge fixes a fair orientation of the messages
for that and all later challenges there. Earlier coherent queries used neither choice. Induction over commands gives
identical accessible states, including the probabilities of classical histories and any earlier stops.

\begin{samepage}
For side zero minus side one use the forward table, reversing order and signs on side one.
Scale by $c_0$: each decision change has main weight $c_0$; a star adds the same sign at weight
$8M\tau_0$ (\S~6). The six signs are $+,-,-,-,+,+$ with stars at $1,3,6$; minus complements the bit.

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}Ycl@{}}
\toprule
Forward change & Main sign & Unscaled statistical allowance \\
\midrule
Certify inactive prefixes &  & $Ng_0\delta$ \\
Uniform tags, actual to canonical & $+^{\star}$ & $\eta_{\rm or}$ \\
Switch roots and plan &  & $T_0'$ \\
Introduce independent tag secrets & $-$ & 0 \\
Identify tag secrets &  & $2N\beta$ \\
Issued tags, canonical to actual & $-^{\star}$ & $\eta_{\rm or}$ \\
Add norm abort, uniformize inactive slots and enter \eqref{eq:15} & $-$ & $N\alpha+NQ\epsilon_R$ \\
Mix inactive messages &  & $\epsilon_{\rm slot}+2Q\delta$ \\
Leave \eqref{eq:15}, restore certification, remove norm abort & $+$ & $N\alpha+NQ\epsilon_R$ \\
Mixed, actual to canonical & $+^{\star}$ & $\eta_{\rm or}$ \\
\bottomrule
\end{tabularx}
\end{center}
\end{samepage}

Thus for an inner difference $\Delta_{\rm in}$ the main list has twelve entries and the correction list six.
With signs included in the tests,
\[
\begin{gathered}
 \left|c_0\Delta_{\rm in}-c_0\sum_{\rm main}g(D_i)
       -8M\tau_0\sum_{\rm corr}g(D_i)\right|\le c_0 E_{\rm in},\\
 E_{\rm in}=2(Ng_0\delta+T_0'+2N\beta+2N\alpha+2NQ\epsilon_R+\epsilon_{\rm slot}+2Q\delta+3\eta_{\rm or}).
\end{gathered} \tag{16}\label{eq:16}
\]
For the reverse orientation complement all indicated bits. All computational endpoints are efficient. The
three applications of \eqref{eq:14} occur outside the norm-abort segment. In its interior the tag is
computed from known $\theta$, and the active decoder has all its stored data. In particular no test samples
the conditional fibers in \S~7. A common row count suffices,
\[
                    s_{\max}=\max(1,NrH,Qb,Nm).
\]
Only one of these uses is made in any execution.

\section{Outer encryption and the challenge-header comparison}

\subsection{Format}

The outer scheme reuses the inner receiver keys. For native width $\ell\ge1$ let
\[
 d_\ell=2^\ell,\qquad s_\ell=4\ell+128D,\qquad S_\ell=2^{s_\ell},\qquad
 j_\ell=2s_\ell+\ell-1 .
\]
The raw string $K$ consists of $j_\ell$ independent uniform bits describing an $s_\ell\times\ell$ Toeplitz matrix and an
$s_\ell$-bit shift $v$, in that order, using the diagonal order of \S~3.8. If the matrix has deficient column rank use the first $\ell$ columns of the identity
instead, without changing any serialized bit. Call the effective matrix $A_K$. Encrypt the \textbf{raw} description with independent inner coins
to get header $H_c$. Write
\[
       Y_x=A_K x\oplus v,\qquad
       {\rm Enc}_{pk}(x;R)=(H_c,Y_x),\qquad H_c={\rm Inner.Enc}_{pk}(K). \tag{17}\label{eq:17}
\]
Include $128D$ independent unused bits and possibly one more unused bit to make the raw tape length even.
These are private coins, relevant to the BGS formalization. All coins in the tape $R$ are fixed across the
basis states of one encryption, and fresh on the next call.

Decrypt the header and check the precise inner width $j_\ell$ and outer body width. Reconstruct the
effective matrix and solve $A_Kx=y\oplus v$, rejecting if unsolvable. Exact lengths increase strictly with
width. Determine the encoding from the total length and require the canonical inner parse. An alternate
width cannot reuse a valid header. Correctness follows from full rank and \S~3.8. With the tape known one
can compute the image, invert it and test the complete string publicly. Compute the clean isometry
$|x\rangle\mapsto |H_c,Y_x\rangle$ by computing the output, erasing $x$ with this inverse, and uncomputing
scratch. Every amplitude has the positive basis-map convention.

The exact bit counts are
\[
\begin{aligned}
 l_{\rm pk}&=w(2dm+rnH+Dv^2w)+h+2DP_0 f_s,\\
 l_{\rm in}(j)&=128D+\tau+1+j+1+2h^2+wb(n+1)\\
 &\hspace{9mm}{}+u_jw(2m+2+o)+2(\nu_j+j)+hH,\\
 l_{\rm ct}(\ell)&=l_{\rm in}(j_\ell)+s_\ell,\\
 l_{\rm coins}(j)&=128D+\tau+2hH+wb(n+1)+2u_j+2\nu_j\\
 &\hspace{9mm}{}+u_j\big(2dw+4m\log C+2o\log E\big),\\
 2v_\ell&=2\left\lceil(j_\ell+l_{\rm coins}(j_\ell)+128D)/2\right\rceil .
\end{aligned} \tag{18}\label{eq:18}
\]

The last two lines count inner coins and the full outer tape. The position bit and signatures are computed
from other draws. The prefix, tag matrix, words and openings have fixed lengths once $j$ is known. In
particular $j_\ell=O(\ell+D)$, the path length is $\widetilde O(n)$, and \eqref{eq:18} proves the sizes in
\S~1. Even the extra purified-game tag of $2v_\ell+\ell$ bits fits the same asymptotic bound. For each of
the $2m+o$ noise coordinates two uniforms are drawn. This accounts for the factors of two in the tape
length. Read the raw description first, then the inner tape, then the unused bits.

The size bounds are asymptotic. The verifier prints exact bit counts at $n=256$ for $T_e=1,L,L^2$.
The constants are large and these choices are unsuitable for deployment.

\subsection{One inner call per challenge, one comparison per experiment}

Stop on a repeated challenge header at the same receiver, using a fixed terminal bit for two-sided games and
a fair score in Test and Fake. The repetition probability in a real or dummy header experiment is at most
\[
                     c_Q=\binom Q2 X^{-128}
\]
by the fresh nonce, even adaptively. For each legal challenge sample the raw description $K$ locally and
request the inner pair $(K,0^{j_\ell})$ at the chosen receiver. On the first side the header is honest. On
the second it encrypts zeros, while the body and every use of this challenge header continue to use the
local $K$. Call this the dummy-header experiment. It is essential that all such uses be simulatable without
the inner tape. Section 12.3 first arranges this for the tagged game.

For an unlogged header use the inner decryption oracle. For a logged header at its receiver use the local
inverse, failure, or the specified record rule of the game. Check all width and syntax conditions. An
identical string at a different receiver follows its own log. In superposition compute the inner answer in
fresh work by one XOR call, use reversible table comparisons and the chosen answer, then undo work including
a second XOR call. The inner answer on a logged header is ignored. Measured classical calls can be processed
in the same manner. For the CEV circuit and literal swaps the final record is only a control.
Disclosures are forwarded. Hence \eqref{eq:16}
applies to the final bit of \textbf{the entire interaction} with $M=2^{\lceil\log\max(1,2T)\rceil}$. No
single-target guessing is used.

\subsection{Law of the hidden injection}

After dummy headers are in place, condition each fresh Toeplitz draw to have full column rank. Before
conditioning a fixed nonzero difference maps to zero with probability $1/S_\ell$. The union bound gives cost
at most
\[
                    \eta_\ell=d_\ell/S_\ell
\]
per challenge, including the rank fallback. This analysis does not sample a conditioned matrix in a
reduction. Write $d'=d_\ell,S'=S_\ell,\eta=\eta_\ell$ temporarily. Single images remain uniform because the
offset is independent. The law of any two distinct images has TV at most $\eta$ to two independent uniforms.
Given one image $Y_x=y$, the chance of any specified body occurring as a different codeword is at most
$d'/[S'(1-\eta)]\le2\eta$. Indeed the rank event is independent of $Y_x$, and one may use pairwise
independence before conditioning and a union bound. With no image revealed the chance of any given valid
body is at most $\eta$. These estimates avoid assuming that a conditioned Toeplitz matrix is a uniform
full-rank matrix.

\section{Adaptive use of a hidden injection}

\noindent\textbf{Hidden-injection estimate.} Under the component and call conditions below, replacing
one record by the single-body mixture costs at most \eqref{eq:20} in final score. After
\S~9.3 the comparison changes \textbf{one} challenge and every subsequent use of its record, with arbitrary earlier
replaced calls and later ordinary calls. We condition on the classical prefix just before this draw, its
dummy header and any independent tag, never on a future transcript. Once a header encrypts zeros,
the local description $K$ of that challenge occurs only in the specified image maps. It is never disclosed.
Future header collisions are decided from header strings, and a future challenge at that receiver uses a
fresh independent code. All later operations other than the stated uses of this record are common channels.
Both evolutions and all components share a dilation space including later controls, coins and discarded
registers. We average the fresh code externally, not as an orthogonal component label. Contractions on a
subnormalized vector represent survival, with orthogonal environments for discarded systems.

The components indexed by $x$ and a possible empty component have input norms $a_x,a_\emptyset$ with sum of
squares at most one. In a nonempty component the immediate answer depends only on $y=Y_x$. In the empty
component it is independent of the code. Replace later uses of the code in that component by a rule
retaining only $y$, or nothing for the empty component. In the applications the two rules agree except
possibly at other valid bodies for this header. The modified prefix is independent of the rest of this code
given $y$. A fixed address in a query therefore has conditional disagreement probability at most $2\eta$ by
\S~9.3. Summing its squared input amplitudes gives expected squared projected norm at most $2\eta a_x^2$.
The same bound holds on an empty component. Telescope with this modified prefix and the original
full-code suffix. As in \S~2, using the
triangle inequality in mean square gives error at most $2T\sqrt{2\eta}\,a_x$ in root mean squared vector
norm. This includes adaptive addresses and measurements.

Let $w_x(y)$ be the resulting component vector at the terminal effect, including that effect's positive
square root. The sum of these hypothetical vectors need not be a physical evolution. Nevertheless its root
mean squared distance to the original vector is bounded by
\[
            e_\ell=2T\sqrt{2(d'+1)\eta}
\]
by $\sum a_x+a_\emptyset\le\sqrt{d'+1}$. The original vector has norm at most one, so the change in averaged
squared norm is at most $2e_\ell+e_\ell^2$.

\noindent\textbf{Mean amplitudes.} Write $D_y,D_\emptyset$ for the two later call maps with only body $y$
retained and with no body retained, in the same dilated space. Assume the immediate vector of component $x$
averaged over uniform $y$ has norm at most $a_x/\sqrt{S'}$. For a fixed $x$ suppose at each later relevant
call that the differences between the single-body and empty maps for distinct $y$'s have orthogonal
\textbf{output ranges}. To preserve cancellation in the mean, we use a single-body prefix and a common empty \textbf{suffix}; the prefix vectors
$u_y$ have norms at most $a_x$. Therefore
\[
 \left\|\frac1{S'}\sum_y (D_y-D_\emptyset)u_y\right\|^2
   \le \frac{4a_x^2}{S'},\qquad
 \|\mathbb E_y w_x(y)\|\le g_\ell a_x,\quad
                      g_\ell=(1+2T)/\sqrt{S'} . \tag{19}\label{eq:19}
\]
The common suffix contracts the mean even if it discards the address. Orthogonality is required only at the
changed call.

For $x\ne x'$, replacing the pair law by independent uniforms costs at most $2\eta a_xa_{x'}$ in an averaged
inner product. Independence and \eqref{eq:19} bound the resulting inner product by $g_\ell^2 a_xa_{x'}$.
Cross terms with an independent empty component cost at most $2\sqrt{d'}g_\ell$ in total. Thus one may
delete all inter-component terms in the averaged probability, at total cost including the vector
replacements at most
\[
         E_\ell=2e_\ell+e_\ell^2+2\sqrt{d'}g_\ell+
                          d'(g_\ell^2+2\eta). \tag{20}\label{eq:20}
\]
What remains is an ordinary mixture with a uniform body in each nonempty component. A mixture already
separated by inaccessible records needs only the one-component bound. All estimates apply to a terminal bit,
a survivor probability or a scored halt with its independent coin. They are uniform over previous quantum
states. We sum them over challenge ordinals, padding missing calls.

\subsection{BZ and fixed-tape specializations}

In BZ a classical left/right challenge returns \eqref{eq:17} and excludes just the exact pair at that user.
In the dummy experiment remember its body $y$. Replacing decryption on that header by failure everywhere
changes only other codewords, so the one-component estimate applies. The retained body is uniform. This
leaves identical central experiments on both sides.

In the Type-2 game the adversary submits two message registers in any joint state with its workspace. Trace
out the unselected register and apply the clean isometry of \S~9.1 to the selected one. Exclude the entire
image at the specified receiver and tape on later XOR queries. This is efficiently checkable from the tape.
At that header decryption always fails, since bodies outside the image already fail. Thus no later call uses
this code. In \S~10 use the expansion $\sum_x|x\rangle|u_x\rangle$ of the selected input with a reference
including discarded systems. The immediate vector $|y\rangle|u_x\rangle$ has mean norm $\|u_x\|/\sqrt{S'}$.
The mixture after deletion is a uniform body tensored with the original reduced workspace, independent of
the global side. Indeed tracing the private copies of discarded registers in $\sum_x|u_x\rangle\langle u_x|$
gives the input workspace state after tracing both submitted registers. This proves the two rows with
statistical costs bounded by \S~13. The same argument handles a consumed real versus maximally mixed input.

\section{Chevalier--Ebrahimi--Vu}

In CEV~\cite[Definition 1]{CEV}, $H_c$ is message-independent and $Y_x$ message-dependent. Both recording
rules have the same real challenge, the fresh-tape XOR
\[
        |x,h',y'\rangle\longmapsto
             |x,h'\oplus H_c,y'\oplus Y_x\rangle .
\]
All three wires may be chosen in arbitrary joint superposition. Real decryption is unrestricted coherent
decryption. The random side uses a new compressed instance per challenge. A nonempty entry records the
submitted message, its substitute and the full ciphertext. On a matching decryption at that receiver XOR the
\textbf{submitted} message. A miss gives ordinary decryption; the earliest match breaks ties. Prior to a
challenge there is no corresponding entry. At one user the second stage can begin with the first challenge.
We instantiate CEV Definition~3 with either the Lemma~2 circuit or the literal two swaps below. Our
tie convention completes the rule for repeated matches; the proof stops at repeated challenge headers.
Here and below CEV section and figure numbers refer to the full ePrint text.

\subsection{Exact maps}

Conjugate the body target by Hadamards. For its Fourier label $z$ put $\chi_z(y)=(-1)^{z\cdot y}$. The
header XOR is common to both worlds including at $z=0$. Suppress the tape in the notation. In the final
computational basis of the private database write
\[
 B_{x,z}=\frac{1}{\sqrt{d'}}\sum_u\chi_z(Y_u)|x,u,H_c,Y_u\rangle,\qquad
 \mu_z=\frac1{d'}\sum_u\chi_z(Y_u).
\]
The empty symbol $|E_0\rangle$ is orthogonal to the records. In the random world the map preserves $x,z$ and appends the
indicated vector before undoing the target Hadamards.

\begin{itemize}
\item \textbf{Lemma 2 and \S~3.4 circuit.} Append $|E_0\rangle$ for $z=0$, otherwise $B_{x,z}$. A reversible
nonzero test controls copying $x$, preparing uniform $u$, writing the ciphertext and applying its phase.
Undo the test from $z$. The two record sectors are orthogonal.
\item \textbf{Literal \S~3.3.} Append
\[
          \mu_z |E_0\rangle+B_{x,z}-\mu_z B_{x,0}. \tag{21}\label{eq:21}
\]
In the ordinary database basis the involution swaps $|E_0\rangle$ with $B_{x,0}$ and fixes their orthogonal
complement. The intervening Fourier addition becomes multiplication by $\chi_z(Y_u)$, giving $B_{x,z}$
before the second swap. Its overlap with $B_{x,0}$ is $\mu_z$. Conjugating an empty/blank swap by controlled
uniform preparation and public evaluation implements the involution exactly. The blank nonempty sector has a
separate flag. The header is fixed classical data for this preparation.
\end{itemize}

The circuit and literal swaps are efficient in \S~9.2 since the header and local code are known.
For either rule random decryption reads only the final private record as a computational-basis control.
Consequently only that completed record may be dephased in this argument for calculating any later
score. Indeed every future operation on a fixed record is block diagonal in its basis, so the final partial
trace drops unequal indices. This does \textbf{not} measure an incoming message or its target.

At $z=0$ the circuit and literal swaps give the empty symbol, retaining the common header XOR.
For $z\ne0$ their squared vector difference is $2|\mu_z|^2$. Work after replacing the header by a
dummy, with $u$ uniform over all $2^\ell$ native inputs, not just embedded application strings.
Before rank conditioning, pairwise independence and zero mean of each nontrivial character give $\mathbb
E|\mu_z|^2=1/d'$. After conditioning this is at most $1/[d'(1-\eta)]$. Orthogonality of the unchanged $x,z$
controls and independence of the fresh code bound the cost of \eqref{eq:21} versus the circuit after
decoupling by
\[
                         L_\ell=\sqrt{2/[d'(1-\eta)]}. \tag{22}\label{eq:22}
\]
The bound survives the entire common future including the record. We use \eqref{eq:22} only in the literal
row. No pointwise vanishing of $\mu_z$ is assumed.

\subsection{The common experiment}

On the real side we separate the entire zero-frequency sector and, for each $x$, group \textbf{all} nonzero
labels $z$ together. Interference within each component is preserved. In the latter
case the immediate vector acquires phases $\chi_z(Y_x)$ and its vector mean over a fresh uniform body is
zero. For the empty component replace later use of this header by failure. For the $x$ component retain the
single address $Y_x=y$, returning $x$ there and failing elsewhere. These replacements disagree only on other
codewords. The difference from the empty rule for distinct $y$'s has orthogonal output ranges because XOR
preserves the address. Equation \eqref{eq:20} applies, including arbitrary header targets. The resulting
process can be implemented as follows.

\begin{enumerate}
\item Separate the whole $z=0$ component and the distinct $x$ components with $z\ne0$ by one projective
measurement followed by the common header XOR.
\item On a nonempty component draw uniform $y$, apply the phase $\chi_z(y)$ and keep just $(i,H_c,y,x)$. On
the empty component retain no body. Undo the target Hadamards.
\item At this header fail except at a retained body, where the answer is $x$. Other headers use their own
rules.
\end{enumerate}

For literal swaps first pay \eqref{eq:22} to reach the circuit. On the random circuit side the dephased
final record already separates exactly those groups. A nonempty record selects a uniform $u$ and gives
phase $\chi_z(Y_u)$. Both rules answer the submitted $x$, not the substitute $u$, on a match. Elsewhere only
another codeword can give a nonfailure. At an empty record any valid body may do so. The one-component
bound followed by discarding the unused substitute gives precisely steps 1--3, including the zero sector and all
future adaptive uses. The earlier and later records are separate. No collision between challenge headers
survives the stopping rule. The comparison works in either direction. Its statistical contributions beyond
the two inner applications are at most
\[
        2c_Q+Q\max_\ell\{2\eta_\ell+2E_\ell+\mathbf1_{\rm literal} L_\ell\}. \tag{23}\label{eq:23}
\]
The BZ and Type-2 rows use the same upper bound with the indicator zero. This argument does not invoke a
one-challenge to many-challenge reduction.

\section{Benedikt--Gagliardoni--Struck, revised Definition 25}

\subsection{The experiment}

Each user and width has an independent secret permutation $\pi$ of the full $2v_\ell$-bit tape. A tagged
call specifies its user and width classically. There is classical forward access $R\mapsto\pi(R)$, no direct
inverse access, ordinary fresh tagged quantum encryption, purified quantum decryption and
\textbf{unrestricted classical decryption}. These are available before and after challenges. We can
additionally give \eqref{eq:2} with whole-image exclusions for challenge tapes at their own receivers,
allowing superposition over users. That additional oracle is optional. It never replaces either BGS
decryption interface.

Perfect correctness makes the error tag in Fig. 13 identically zero. Ordinary tagged encryption consumes a
message register and returns
\[
                 |x\rangle\ \longmapsto\
               |{\rm Enc}_{pk}(x;R),0^\ell,\pi(R)\rangle .
\]
For tagged decryption on $(c,e,t')$, use $R=\pi^{-1}(t')$. The valid subspace is spanned by
$e=0^\ell,\ c={\rm Enc}_{pk}(x;R)$ for some $x$. Measure validity. On that subspace return the coherent
inverse $|x,t'\rangle$, preserving superpositions across valid tags subject to the subsequent class
measurement. On failure discard the input and return a fixed failure state. Indeed the residual in Figs.
14--15 is zero exactly when the forward purification of the tentative inverse equals the supplied string.
The error coordinate must then be zero, and the remaining equation is precisely the displayed image
condition. Distinct valid inputs have distinct $(x,t')$. Computing the inverse and erasing the old valid
input by the forward circuit implements this action. Measuring the full residual and discarding all invalid
outputs has the same channel on accessible registers as retaining an orthogonal copy of the invalid input in
the environment. One can map explicit ordinary failure to a fixed message for the paper's implicit rejection
convention. It has no effect on this validity condition.

In \textbf{Test} choose one fair bit $b_T$. For each challenge consume the submitted register when $b_T=0$,
or trace it out and use the independent maximally mixed state when $b_T=1$. Return fresh tagged encryption.
On every valid quantum decryption measure the returned permuted tape by the classes of distinct past
challenge tags at that receiver and width and their joint complement. Do not separately announce the class.
For one challenge this is exactly the two-outcome measurement of Fig. 17. Classical decryption remains
ordinary. Score one for guessing $b_T$ correctly.

In \textbf{Fake} discard each submitted register. Prepare $(d')^{-1/2}\sum_x|x,x\rangle$, retain the second
half and the fresh tape, and give tagged encryption of the first half. Quantum decryption makes the same
class measurement as in Test. A challenge class hit triggers the test
\[
                     \Pi_{\rm eq}=\sum_x |x,x\rangle\langle x,x|
\]
on the recovered message and the retained half. Abort with cheat upon equality. Otherwise return the
projected answer. Measuring the raw tape class before re-permutation is equivalent. On a classical
decryption $c$ run the detector on $(c,0^\ell,\pi(R_j))$ for each applicable past challenge $j$, discarding
its response. Duplicate tags are processed chronologically. If still running, return ordinary decryption. At
normal termination ignore the guess and score cheat with probability $1/2$. For one challenge these are
Figs. 18--19. Define
\[
             a=\Pr[\mathrm{Test\ wins}]-\Pr[\mathrm{Fake\ cheats}].
\]
All uses of a retained Fake half are diagonal controls in its computational basis, including the complement
projection. Tracing it at the end thus permits dephasing that half at its creation without affecting the
score. Fake can equivalently retain a uniform $x$ and give its tagged basis encryption. No such dephasing is
assumed for Test.

\paragraph{Order of changes.}
Coherent inverse validation requires restricting unseen valid tags before changing the classical graph law.
We then reserve challenge outputs, stop on repeated challenge headers and substitute dummy headers in both
games. Comparing survivors bounds Test from above and Fake from below. The joint $F$ counts forward calls,
ordinary tagged encryptions and challenges together; only the hypothetical inverse probe needs $F+1$.
The clock choice, ideal variant, multiple challenges, disclosures and optional excluded XOR are our
conventions, not additional requirements of Definition~25.

\subsection{Choosing the game permutation}

BGS~\cite{BGS} asks the challenger to choose a post-quantum pseudorandom permutation (PRP) and explicitly
gives \textbf{classical} forward access (\S~5.1, p. 24). For every polynomial public clock $F$ of \S~1,
one fixed generator takes $n,\ell,F$ and samples a permutation per receiver and width, lazily if needed.
The PKE, its security parameter and every other game interface are independent of $F$. The efficient game
for each clock is distinct from the ideal permutation variant. We fix the generator before quantifying
over polynomial bounds $F(n)$ and adversaries within them. The challenger supplies $F(n)$ without inspecting
the strategy, queries or score. A fixed finite degree of independence would not justify the transcript
estimate for arbitrarily large clocks.

The generator uses four independent Feistel rounds~\cite{LR}, $(l,r')\mapsto(r',l\oplus f(r'))$, on $v_\ell$-bit halves. Each round
function is the XOR of an independent ordinary post-quantum pseudorandom function (PRF) and a uniform
polynomial of degree less than $F+1$ over a binary field, restricted to padded inputs and projected to the
first $v_\ell$ output bits. The extension degree is the smallest power of two at least $v_\ell$ in the field
tower of \S~3.5. The Vandermonde determinant at distinct inputs gives exact $(F+1)$-wise independent uniform
outputs, even conditional on all PRF masks.

The ordinary masks serve \textbf{only} to put this permutation in the specified PRP class under \S~2.
The statistical transcript bound will instead use the polynomial masks.

\begin{itemize}
\item A pseudorandom generator outputs $(W,W\omega+e)$ on $8n$ rows. Its seed contains bits for $W,\omega$ and
$8n\lceil\log(2T_e+1)\rceil+D$ bits for the error vector. Partition the unit interval in lexicographic order
by the exact product probabilities and use a uniform grid of that bit length. Rounding the endpoints costs
at most $2^{-D}$ in TV by counting intervals. Find the interval by refining product prefixes using the
dyadic binomial probabilities, in polynomial time. The extra input beyond $W$ has fewer than $8nw$ bits by
\eqref{eq:4}. The output extends the seed and is pseudorandom by the assumption and this approximation.
\item Truncate to one-bit stretch, emit a bit and iterate on the remaining seed to get a length doubler.
Replacing the earliest remaining expansion of a uniform independent seed gives the usual polynomial hybrid.
For a keyed function use the doubled seed's halves as children in a binary input tree~\cite{GGM}. With
classical queries replace the expanded nodes lazily level by level, reusing already sampled children. Once
previous levels are uniform, every new node receives an independent uniform seed, so each change uses a
single doubler sample. Polynomially many independent trees supply the output width. The simulation preserves
arbitrary private quantum work between classical calls. This proves ordinary post-quantum PRF security.
\item For the qualitative PRP claim one may replace the four PRFs by truly random functions, since classical
permutation queries can be answered by classical round queries. XOR with independent polynomial masks leaves
random functions random. The next counting argument then holds at \textbf{every} polynomial transcript
length and proves pseudorandomness. These qualitative hybrids are absent from the quantitative bound
\eqref{eq:1}. In that bound the masks are never switched and no classical PRF oracle is asked a quantum
query.
\end{itemize}

The probability of realizing a partial permutation of $j\le F+1$ distinct pairs is at least
\[
       (1-2\binom j2 2^{-v_\ell})\,2^{-2v_\ell j}.
\]
Indeed, the first round produces a collision among its right halves with probability at most $\binom j2 2^{-v_\ell}$:
inputs with equal right halves have different left halves. Running the last round backwards gives the same
bound for collisions among the inputs to round three. Given no collision at either end, each middle round
must meet $j$ prescribed values at distinct points. For a uniform permutation the probability of the partial
mapping is $1/(2^{2v_\ell})_{\underline j}$, using the falling factorial. The ratio is at least $1-2\binom
j2 2^{-v_\ell}-\binom j2 2^{-2v_\ell}$ by the product bound. This argument applies to adaptive classical
transcripts including inverses. For fixed pairs the intervening algorithm contributes the same conditional
factors even with quantum memory. Repeats impose no further constraints and inconsistent transcripts have
zero mass. Multiplying over independent instances and summing negative differences gives TV at most
\[
                   \delta_F=3\binom{F+1}2 X^{-64}, \tag{24}\label{eq:24}
\]
since $v_\ell\ge64D$. The same estimate bounds final event probabilities for any common quantum continuation
using only these classical consultations.

\subsection{Removing the dependence on unknown challenge tapes}

One cannot directly appeal to \eqref{eq:24} while the tagged decryption has coherent access to inverse
validation. First, with genuine keys and all tapes available, keep the classical graph of every forward
call, ordinary tagged encryption and challenge. Define a restricted decryptor that treats every tag outside
this graph as invalid, and uses exactly the prescribed coherent action for entries in it. The internal Fake
classical checks already supply known tags. Validity and the inverse on valid inputs can both be implemented
from the public key and the tape, using \S~9.1.

In a \textbf{restricted prefix} the permutation is consulted only classically. For analysis sample the
address of one incoming query and add a hypothetical inverse call on its tag. With a uniform permutation, an
unseen output has a uniform inverse among unused tapes, conditional on the prefix. Validity requires
matching the fresh signed $128D$-bit nonce in that tape. Since at most half the domain is occupied, the
weight on unseen valid inputs is at most $2X^{-128}$ on average. For the actual permutation the same event
costs at most $\delta_F$ more by \eqref{eq:24}. This test uses at most $F+1$ classical consultations and
need never be run by the reduction.

The two dilations agree off unseen valid inputs and use the same orthogonal environment for all common
failures. Telescoping with a restricted prefix and unrestricted suffix bounds the total change by
$2T\sqrt{2X^{-128}+\delta_F}$. In the fully restricted game all quantum validation uses only reversible
lookups in a classical graph. Now change the graph law to uniform permutations by \eqref{eq:24}, at cost at
most $\delta_F$. For an initially uniform permutation, $\delta_F=0$.

In the lazy graph we reserve a fresh unused tag for each challenge without entering its raw tape in the
lookup table. Ordinary forward and encryption calls share a consistent table and draw unused outputs outside
the reservations. The coupling to the previous law holds until two calls, at least one a challenge, share a
raw tape. Each challenge has fresh uniform dummy bits ignored by encryption. In the reservation experiment
these bits remain independent of the entire simulation, even of an adaptively chosen later input.
The collision cost is therefore at most $\binom F2 X^{-128}$ by a
union bound in the reservation experiment, without conditioning on prior guesses. For strict polynomial time
try $64D$ independent output draws per new entry or reservation, aborting on exhaustion. The extra cost is
at most $F X^{-64}$. In total the per-game cost to this point is at most
\[
        D_F=2T\sqrt{2X^{-128}+\delta_F}+\delta_F+
                 \binom F2 X^{-128}+F X^{-64}. \tag{25}\label{eq:25}
\]

Until the repeated-header stop there is at most one challenge record for a receiver and header. Resolve
duplicate challenge tags chronologically before reservation; reserved outputs are distinct and disjoint
from ordinary entries. A repeated ordinary input keeps its original pair. On a reservation the valid
inputs have exactly $e=0^\ell$, its header and a body in the local code.
Compute the inverse from the local code and erase the valid input by recomputation. On an ordinary graph
entry recompute the public image for its actual tape, even if its header equals a challenge header. The tag
distinguishes these maps. Measure only validity, the required class on success, and the required equality in
Fake. In particular the joint complement of the reserved classes is left coherent. Ordinary classical
decryption uses the local inverse on challenge headers and the forwarded decoder elsewhere. The optional
excluded XOR fails on the entire challenge header. The reservation implementation no longer needs the
challenge inner tape. Thus \S~9.2 applies to both Test and Fake, with their actual scored bits, before any
further comparisons.

\subsection{A common surviving process}

With dummy headers, a valid tagged quantum query hits when the prescribed class measurement finds a
challenge tag. Ordinary classical decryption hits on a valid codeword under a challenge header. Neither
requires a new measurement in Test. The extra excluded XOR never hits.

For an upper bound we let Test win at the first hit. A loss now requires both survival and a wrong guess.
The opposite inequality is needed for Fake. Stopping at the first hit and scoring cheat on equality or a fair
bit otherwise gives a lower bound: continuing after failed equality cannot reduce the score below one half. Without a hit the score remains a
fair bit. The dephased Fake reference tests exactly the issued body.

For Test, \S~10 bounds the joint event of survival and a wrong guess, purifying the independently mixed
challenge if needed. Given a retained body $y$, a classical decryption at this header stops at $y$ and otherwise
fails. On the reserved tag a valid hit removes precisely the input $(H_c,y,0^\ell,t')$ from the surviving
map. Other bodies now fail. The difference from all-failure for distinct $y$'s has orthogonal output ranges
since the invalid environment stores the input. For a classical query keep its measured address in the
private history. The optional XOR already rejects this header. The immediate vector $|y\rangle|u_x\rangle$
with fixed tag and header has mean norm $\|u_x\|/\sqrt{S'}$. No surviving operation now uses the plaintext
of that challenge. Thus \eqref{eq:20} leaves precisely a traced-out input and a uniform retained body, with
the correct reduced state of the reference.

For Fake, condition on the uniform retained $x$ and $Y_x=y$. Remove all other codewords of this record by
the one-component argument. The retained one always detects when hit. This argument keeps earlier
terminations, including stops on other records, in the common continuation. Drop $x$ once only the body
matters. For each game the cost after \S~9.2 is at most $Q\max_\ell(\eta_\ell+E_\ell)$.

The surviving maps of the resulting two processes agree. The Test bit no longer affects survival or the
surviving guess register. With survival probability $s_0$ the upper Test score and lower Fake score are both
$1-s_0/2$. For exact bookkeeping on earlier header-collision or sampling aborts, choose the terminal score
on those branches to be a fair bit in \textbf{both} experiments, and count these branches as coin-scored
survivors. Equivalently halt the process there with an independent uniform guess. This convention is used
from the corresponding stopping step onward and has the same charged probability bound. Thus \eqref{eq:23}
with the indicator zero and $2D_F$ added suffices for the one-sided score. The argument never forces Test to
reject a legal replay.

\subsection{Separate corollary for a fixed family}

Fixing the generator of \S~12.2 with degree-zero polynomial masks for \textbf{all} adversaries changes the
conclusion. We still obtain asymptotic security under the same assumption, but the quantitative statement
\eqref{eq:1} for the efficient game uses the clock in \S~12.2.

With genuine keys sampled locally, choose an independent uniform ordinal among the $T$ padded calls.
Simulate a restricted prefix and output zero on an absent or inapplicable call. Otherwise inspect one
proposed tag as in \S~12.3, making at most one classical inverse consultation, and output its unseen-valid
indicator. A second experiment outputs the final score of the whole restricted interaction
using only forward consultations. In both experiments every use of a supplied permutation interface is
classical, even though a graph compiled from the answers can later be read coherently. Compare to uniform
permutations and let $\varepsilon_\pi$ bound the absolute gaps of both experiments for both games. For
the first this is the gap of the \emph{average}, not a maximum over ordinals. Jensen bounds the sum of
square roots by $T$ times the square root of that average weight.

This quantity for the averaged and whole-run tests is negligible. The fixed four-round construction is
secure even for classical forward and inverse queries by the qualitative hybrid in \S~12.2. With multiple
instances, replace the masked PRFs at each first-used instance and round in a polynomial hybrid, then apply
the same transcript count with fully random rounds. In a simulation needing several classical random
functions, independent lazy tables with at most polynomially many entries suffice. A polynomial hybrid can
use a uniformly selected padded change and sum signed differences, so uniform security suffices.

In the first step of \S~12.3 the unseen valid weight is now at most $2X^{-128}+\varepsilon_\pi$ on average.
The switch of the fully restricted graph law costs at most $\varepsilon_\pi$. Thus relative to the bounds
for an ideal permutation the extra allowance across both games is at most
$4T\sqrt{\varepsilon_\pi}+2\varepsilon_\pi$. All later steps, including the inner test, are unchanged. This
proves the corollary. The use of classical inverse security in these two hypothetical tests demands no
inverse interface for the BGS adversary. We do not absorb this computational allowance into \eqref{eq:27}.

\section{Finite accounting with zero additive error}

The dummy experiments in \S\S~10--12 give either equality of central bits or the one-sided inequality
needed for BGS. Equation \eqref{eq:16} takes the first experiment to its dummy version; reversing
\eqref{eq:16} takes the second dummy version back to its original. Each inner difference concerns one wrapper on
\textbf{all} the challenges of that side. The two wrappers can simulate different experiments with the same
adversary. For BGS, for instance, the two inner differences are Test win with honest versus dummy headers
and Fake cheat with dummy versus honest headers. They bound the desired difference after adding the
statistical costs of the tag simulation and the common surviving process. We bound both call counts by the
same limits and implement negative signs by complementing outputs. This leaves
24 signed main tests and 12 signed correction tests. Writing $E_*$ for the total unscaled allowance yields
\[
\begin{aligned}
 c_0a&\le c_0\sum_{i=1}^{24}g(D_i)
          +8M\tau_0\sum_{i=1}^{12}g(D_i')+c_0 E_*,\\
 E_*&=2E_{\rm in}+2c_Q+2\mathbf1_{\rm BGS}D_F
          +Q\max_\ell(2\eta_\ell+2E_\ell+\mathbf1_{\rm literal}L_\ell).
\end{aligned} \tag{26}\label{eq:26}
\]

It remains to compare the allowance with the gap available from a single row. The estimates use
$X\ge2^{128}$, $N,Q,T,F\le X$, $M\le2X$ and the dimension bounds in \eqref{eq:4}.

\begin{itemize}
\item $\alpha\le2X\delta$, $\beta\le2X\delta$, $T_0'\le2X\delta$. Since $H-h\ge64D$ and $\epsilon_R\le
X^{-63}$, \S~5.4 gives $Z\le X^{-62}+2X^{-61}\le X^{-60}$. Thus $\eta_{\rm or}\le X^{-11}$ and $E_{\rm
in}\le X^{-10}$, including both norm aborts and the displacement tail.
\item $S'=(d')^4X^{128}$, so $\eta=(d')^{-3}X^{-128}$, $e_\ell\le4X^{-63}/d'$ and
$g_\ell\le3X^{-63}/(d')^2$. Substitution in \eqref{eq:20} gives $E_\ell\le X^{-61}$. The literal row uses
$d'\ge X^{64}$ and $L_\ell\le2X^{-32}$.
\item $c_Q\le X^{-126}$. Equations \eqref{eq:24} to \eqref{eq:25} give $\delta_F\le3X^{-62}$ and $D_F\le
X^{-29}$. Consequently $E_*\le X^{-9}$.
\end{itemize}

The last step reserves one branch of the mixture for an \textbf{unconditioned} comparison. On a single row,
the event that the matrix row is zero and the centered response is in $[-T_e,T_e]$ has signed probability
difference
\[
                  g(D_{\rm pad})=X^{-1}(1-(2T_e+1)/q)\ge1/(2X). \tag{27}\label{eq:27}
\]
The matrix event has probability $1/X$ under both laws. On it the genuine response is an error and always
lies in the interval. Uniform mass there is $(2T_e+1)/q$. The test returns the event bit on the supplied
sample. It never requests a conditioned sample, retries a decision instance or receives a promise on the
matrix. The exact LWE law is important for this step.

Each branch draws on the same $s_{\max}$ rows, ignoring any excess. Normalization requires no sign information:
\[
 b_1=\sum_{j=0}^{D}\lambda_0^j\le9/8,\qquad b_1c_0=1-\lambda_0^{D+1}.
\]
Before any adversary execution the test draws exactly one branch with the following probabilities.

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}Ycl@{}}
\toprule
Branch & Number & Probability per branch \\
\midrule
Signed main test & 24 & $b_1c_0/32$ \\
Signed correction test & 12 & $b_1\,8M\tau_0/32$ \\
Event \eqref{eq:27} & 1 & $1/32$ \\
Constant zero & 1 & unused probability \\
\bottomrule
\end{tabularx}
\end{center}

Sample by partitioning a common binary grid into consecutive intervals of the displayed masses, using one
uniform grid point. All probabilities are dyadic with precision $O(JD)$. The geometric sum has polynomial
bit length. Since $M\le2^{J+1}$, $8M\tau_0\le2^{4-7J}$, so the total assigned mass is at most one. By
\eqref{eq:26}, \eqref{eq:27}, linearity and $|a|\le1$,
\[
\begin{aligned}
 32g(\mathcal R)&\ge b_1c_0 a + g(D_{\rm pad})-b_1c_0 E_*\\
 &\ge a+g(D_{\rm pad})-b_1c_0 E_*-\lambda_0^{D+1}\ \ge\ a .
\end{aligned} \tag{28}\label{eq:28}
\]
Here $\lambda_0^{D+1}=2^{-16J(D+1)}\le X^{-64}$ since $J\ge16$. This proves \eqref{eq:1} in a fixed
direction regardless of sign, including a negative BGS score.

The selection is independent of the decision input. No branch uses more than one run of the adversary or
more than one copy of its auxiliary input. No estimates of success probabilities, rewinding or
inverse-adversary gates occur. The small statistical allowances are absorbed only in the inequality on
decision advantages. Honest decryption is exact by construction.

\section{Scope and reproducibility}
Equation~\eqref{eq:28} gives a single-execution advantage inequality, not equality of the intermediate channels or an optimality claim for the constant $32$. The statistical lower bound in Part~I applies under its stated hypotheses. Part~III verifies these for the construction and separates them from the hypotheses behind the size bounds.

With \textbf{Python 3.8+}, run \texttt{python3 -I -B -W error verify.py}. The standard-library verifier checks 4,344 parameter sets and 21,720 field-length reconstructions. At $n=256$ the first admissible values of $w$ are $132,136,140$ for $T_e=1,256,65536$, respectively. Small examples test identities for salted paths, affine compilation, shared masks, periodic moments, noise overlap, decoding, coherent interference, recording and dyadic accounting. Some character, entropy and norm comparisons use floating-point tolerances. These checks neither execute the full scheme nor prove an asymptotic theorem or a hardness assumption.

\clearpage
\part{Application and scope of the bounds}
\setcounter{section}{0}
\renewcommand{\thesection}{III.\arabic{section}}

\section{Applying the modulus theorem}
The $T_e=L$ and $T_e=L^2$ profiles in Table~\ref{tab:profiles} match those of version 1.2.0~\cite{PengWu120}. Agreement of exponents alone says nothing about the evaluation rule. The structural comparison requires a single displaced last row, read-once evaluation with bounded digits chosen before each projection, cancellation on the planned path and a statistical change of the inactive mask. We check these conditions for the salted construction and identify where a negligible failure probability in an earlier path planner requires a separate qualification.

\subsection{Correspondence of variables}

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}R{.17\linewidth}R{.36\linewidth}Y@{}}
\toprule
Part I & Part II realization & Reason \\
\midrule
$a,W,\Delta,u$ & $1-\sigma,A',q/2+1,v_{\rm loss}$ in \eqref{eq:15} & Single displaced last row with odd multiplier \\
$t,e$ & $T_e,e_i$ in \eqref{eq:15} & One fresh centered binomial error per data coordinate \\
$Y_i,G_i,R_i$ & \eqref{eq:6}, $G_v$ and the ternary masks & Width $g_i=vw$, independent centered entries of fair parity \\
$U_\lambda,c_\lambda$ & Row of $U$ and $\epsilon_\lambda+(q/2)(\pi_0)_\lambda$ in \eqref{eq:11} & Condition on the path and the fresh offsets first \\
$B_\lambda,K$ & $B^{(\lambda)}$ of \S~3.5 and digit differences of \eqref{eq:7} & Affine expansion compiled before $U$ and the masks \\
$o,b,D$ & \S~2 and \eqref{eq:3} & Each near-linear, with $D=nw$ \\
$x=Y^\top\bar u$ & $R_{(a)}^\top e_i\bmod q$ in \S~7.3 & True for the issued path because $B(\pi_0)=0$ \\
$u_0,j_0$ & $u_\ell,\ell$ in \S~3.8 & Here $\ell$ denotes inner width. Product noise even permits an arbitrary polynomial number of repetitions \\
\bottomrule
\end{tabularx}
\end{center}

The $j_0$ in Part~I is a pad length, not the group count. For inner width one use the product-noise
argument: $u_1=8(16D+1)$ need not meet the rate bound. Actual outer headers have
$j_\ell\ge256D+8$, hence $u_{j_\ell}/j_\ell=8+128D/j_\ell\le8.5$.

For necessity, fix a first planned challenge at one user and expose its potential data before applying the
private norm abort. All rows of $U$ are independent. The plan and offsets are independent of the projection
masks and of these rows. For the earlier planner, either supply a valid potential completion and charge
planning failure separately, or condition on success of the whole presampled plan, independently of masks
and rows (not on reaching a vertex). In the
salted variant there is no planning failure. Public key position checks and signatures are postprocessing of
the packet. They do not affect the marginal on which the bound is proved. One can fix the selector for the
displacement calculation and then average. There is no conditioning on the success of a norm check in
\eqref{eq:B1}.

The state at a read is determined by the input, the ordered prefix of the hypothetical bits and the modular
accumulator. Its children depend on deeper projections and the current row. The digits in \eqref{eq:7} have
absolute value at most one. Even though the same shift is reused at many states, the argument fixes the
whole tape of shifts. In particular \textbf{the lower bound does not require a lower bound on the variance
of a public digit randomizer}. Removing the shifts, changing their seed length, or deterministically
choosing a different bounded representation satisfying \eqref{eq:A5} has no effect on the proof.

\subsection{Why there are many active columns}

For either path compiler take the appended slack bit in each AND equation. It has coefficient $-1$ in
exactly one affine equation and never occurs in hash or carry equations. In a valid path, flipping it makes
exactly that group nonzero, with value $1$ or $-1$ in a single position. If that position is $i$ in the
group, the unit-power columns of the coefficient matrix for this bit in that group are
\[
                       -J_v^\top L_i D_c\pmod q.
\]
The reduction of $L_i$ modulo two is invertible. The binary code generator $D_c$ has full row rank, since a
polynomial of degree below $v'$ vanishing on $4v'$ field points is zero. Consequently the displayed matrix
has rank $v$ over the binary field. At least $v$ columns have an odd entry and therefore order $q$. There
are at least $2Jh$ distinct gate slacks in both variants. This gives at least $2Jhv\ge n^2$ active pairs
outright, regardless of the public hash matrices, verification key or particular path. Padding in the final
group and carries at the last bit cause no loss. The argument works for arbitrary reordering of the
equations before grouping.

The more general count in Part I A.2 allows an entirely different path system. A proof relying on scarcity
of valid strings and recovery of two low bits from the noiseless joint output for each nonzero difference
already forces the same two powers of $n$ up to logarithms. The explicit slack proof above avoids having to
infer either of these properties from external security definitions.

\subsection{The noise and data requirements}

The two encryption noise scales are $C$ and $E$. The support in \S~3.8 is strictly inside their boxes and
\eqref{eq:4} makes both scales at most $q/64$. Independent coordinates give \eqref{eq:A7} on every column.
The same argument covers any retuning that keeps independent noise in a common arc of length at most
$q/2-q/\operatorname{polylog}(n)$ per coordinate. Rotate its center to zero to lower-bound the real part of
the first Fourier coefficient. This uses no formula for triangular noise.

A certified prefix recovers the retained secret for every data word in the smaller box as soon as
$(a_0+1)C<q/4$. If $(a_0+1)t<q/4$, the zero word cannot have both the zero explanation and one with
displacement of last coordinate $\Delta$. These inequalities hold by Part II \eqref{eq:4}. For the version
1.2.0 comparison, take the same first margin. For the second one may use, for all sufficiently large $n$, $m
t=\widetilde O(n t)$ and $q\gtrsim_{\log}n^{5/2}\sqrt t$ under the following sufficient parameter rules:
$K_*\ge32\sqrt{bw\Lambda}$, $R_*\ge32K_*\sqrt{2m}$, $b\ge n$, $\Lambda\ge n^2$, $m\ge n$, $C\ge\sqrt{mt}$
and $q\ge64 R_*C$. For either error law $n t=o(n^{5/2}\sqrt t/\operatorname{polylog}(n))$.

There is also an independent statistical justification for a retuning. A uniform retained matrix of size
$(n+1)\times m$ has, except with probability at most $q^{n+1}2^{-m}$, no nonzero vector whose image is in
the coordinate box of radius $q/8$. This is the subgroup pairing bound from Part I E.1. Transfer this
property to the actual retained matrix at cost at most $(g_0+1)\delta$ by Part II \S~3.1. It implies both
required separation conditions whenever $2C,t\le q/8$. This argument uses only $m\ge4nw$ and the statistical
closeness of the slot. In particular the necessity proof does not assume the sufficient modulus inequality
of the upper construction.

For the specific operation of changing the inactive message there is an even simpler way to handle a hidden
index if retained uniqueness alone is known. Here $G$ means \emph{surviving}, separated, large-displacement
draws with the index temporarily given. Pick a fixed $a_*$ with $\Pr(G,a=a_*)\ge\Pr(G)/2$. Project the two compared
laws onto the public pre-mask observations and the single visible XOR mask at $a_*$. On $a\ne a_*$ their
subdistributions are identical, so they cancel in the signed difference of measures. On $a=a_*$ apply
E.1--E.2 with the fixed index. Changing the message there from zero to a uniform independent string has TV
at least $\Pr(G\mid a=a_*)/16$ conditional on that index (the zero-mass case is trivial). Hence the
unconditional TV is at least $\Pr(G)/32\ge[p_{\rm big}-p_{\rm stop}-p_{\rm sep}]_+/32$, and some fixed
change reaches at least this average. No index is included in the projection. This covers one bit as well.

\subsection{Where each power comes from}

In the unsaturated part of \eqref{eq:B1}, omitting only polylogarithms, the contribution to squared
displacement as a fraction of $q^2$ can be read as
\[
 \frac{
 \overbrace{n}^{\rm columns}
 \cdot\overbrace{n}^{\rm independent\ tag\ rows}
 \cdot\overbrace{n}^{\rm reads}
 \cdot\overbrace{n}^{\rm digit\ energy}
 \cdot\overbrace{nt}^{\rm slot\ error\ energy}}{q^2}.
\]
The proof establishes these factors by alternating differences, parity, conditional moments and character
means. Treating the factors as independent random variables would not justify the multiplication. The
projection masks are shared across the tag rows. For the narrower law, $t=\Theta(n)$, the lower scale in
\eqref{eq:B1} is $\min(n,n^6/q^2)$ up to powers of logarithms. It saturates at order $n$ at $q=\widetilde
O(n^{5/2})$. At $q=n^{3-\eta}$ for any fixed $0<\eta<1/2$ it is of order $n^{2\eta}$, still too large. The
theorem covers both ranges and logarithmic slack at the boundary.

\subsection{Scope}

The quantifier is over evaluation rules and statistical switches satisfying the stated interface. In
particular it is independent of the number of adversary executions, quantum query schedule, choice of a
spectral norm estimate, and target size of the negligible budget. It applies to a single-execution proof and
would also apply if several executions were allowed with the same statistical step. The zero-additive
theorem in Part II establishes sharpness in the single-execution setting.

The names ``dual slot'' and ``gadget'' by themselves do not define a mathematical class. Among the
hypotheses with work to do are the following.

\begin{itemize}
\item The tag rows are independent after conditioning on the initial data. Programs may use disjoint groups
of polylogarithmically many rows with independent inputs, as proved in Part I D.1. The product formula uses
independence of those groups conditional on the entire shared mask array. A single program combining all
rows need not have that property.
\item Digits are chosen from deeper tables before the matching projection is used. It is this restriction
that makes the row differences a sequence of conditionally centered increments. An arbitrary circuit taking
all the projection inputs at once need not satisfy this exposure order.
\item Bounded centered masks of fair parity provide both projected dispersion and a controlled fourth
moment. Statistical hiding of the public key alone does not imply this full conditional law. The main
theorem uses the mask law of the construction. Part I D.2 gives conditional dispersion and moment hypotheses
covering correlated masks in the range containing quadratic compression for the narrower profile.
\item The joint observations have noise with the specified character means and covariances. For example,
unrestricted uniform residues have zero means. A displacement alone would prove nothing about overlap for
such a law.
\item The proof uses statistical extraction on the displaced experiment. Perfect correctness and the absence
of a setup do not imply this particular security proof. No lower bound for arbitrary perfectly correct LWE
encryption or arbitrary quantum reductions is inferred.
\end{itemize}

\begin{samepage}
\section{Size bounds for the same interfaces}

We adapt the communication and projection arguments of version 1.2.0~\cite{PengWu120} to the salted tree.
Equations \eqref{eq:S1} to \eqref{eq:S4} concern the communication bound and the affine tag map.

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}R{.23\linewidth}YR{.30\linewidth}@{}}
\toprule
Object & Hypothesis & Necessary bits before negligible corrections \\
\midrule
Tag matrix & Fixed affine response, intended bits recovered, no mixer choice & $bnw$ per call \\
General matrix summary & Used before responses, recoverable, same rare-event gap & $\Omega(nb)$ per call after amortization \\
Public projections & Left-invariant unshifted law and statistical hiding & $Dd^2w$ for the unit columns in one slot \\
\bottomrule
\end{tabularx}
\end{center}
\end{samepage}

Here $n\ge2$ is the plain LWE dimension, $q=2^w$, $D=nw$, $d=n+1$ and $b$ is the augmented path length. Both
upper and lower size orders concern short application strings, including the common native width
$64D+\ell_{\rm app}$ for $\ell_{\rm app}=\widetilde O(n)$. The lower bounds do not specify the optimal
dependence on arbitrarily long messages. The outer encryption transmits the complete inner header. The two
size results use different hypotheses and neither is a universal bound for encryption from LWE.

\section{A one-secret communication bound}

Let $W$ have $s$ independent uniform rows in $\mathbb Z_{2^w}^n$. The structured distribution uses a uniform
secret $\theta$ independent of $W$, unknown to the algorithm using the sample. The reduction receives either
$W\theta+e$ or an independent uniform $s$-vector. The error is fresh independent noise or fixed in the
independent auxiliary data $B$. Given the retained data, adding it is the same channel in both laws and
preserves the uniform comparison. Auxiliary coins cannot select a hidden response-dependent channel.
Fixing these coins leaves the matrix and secret independent uniform.

The reduction uses the following interface.

\begin{itemize}
\item Fix auxiliary coins or data $B$ independent of the fresh matrix and secret. They can include
preplanned paths, keys for unrelated operations, a choice of messages, shared public randomness and fixed
receiver data. Coins for independent noise can also be included.
\item Form a summary $S$ from $W,B$ and local randomness independent of the secret and response,
\textbf{before using the response}. After this operation the only matrix information available to the
response processing is $S$. Include in $S$ any correlated randomness that remains available there, or fix
the randomness in $B$ first.
\item An arbitrary common channel processes the response, $S,B$ and fresh independent randomness. The
observer testing the resulting event can additionally use $\theta,S,B$. In particular the channel can add a
path-dependent offset, mix all rows and publish any subset of its data. Private predicate evaluation in the
comparison can know the tag secret even though the reduction making the switch does not.
\end{itemize}

To get a \textbf{wire bound}, require the summary to be recoverable from transmitted descriptions, given
$B$. A public matrix seed expanded locally on both sides is one such description. A private workspace of the
reduction that depends on $W$ and is later used jointly with the response need not be recoverable. For that
case the theorem bounds the summary, with no deduction about the length of the final encoding unless its
cost is accounted for. We quantify this distinction below.

Let $\mathcal G$ be the event that $\theta$ has an odd coordinate. Its probability is $1-2^{-n}$.
Conditional on $\mathcal G$, let $p_1$ and $p_0$ be the probabilities of any one event in the structured and
uniform experiments, respectively. Then
\[
 \boxed{ H(S\mid B)\ \ge\ I(S;W\mid B)\ \ge\ n\,d_2(p_1\Vert p_0). } \tag{S1}\label{eq:S1}
\]
Here $d_2$ is binary relative entropy. In particular, if $p_0\le 2^{-a}$, the right side is at least
$n(p_1a-h_2(p_1))$, with $h_2$ binary entropy. There is no efficient distinguishability premise.

\noindent\textbf{Proof.} A random change of basis lets us compare one column with the whole matrix.
Let the invertible $n\times n$ matrix $T$ over $\mathbb Z_{2^w}$ be uniform and independent of everything
else. Each column is uniform on $\mathcal G$. Indeed any vector with a unit
entry extends to a basis by a row permutation and elementary elimination, so the invertible group is
transitive there. Since $W\mapsto WT$ is bijective for fixed $T$, subadditivity of conditional entropy gives
\[
 H(W\mid B,S)=H(WT\mid T,B,S)
 \le \sum_{j=1}^n H(WT_j\mid T,B,S)
 = n H(W\theta\mid\theta,B,S,\mathcal G).
\]
The summands use only the indicated column because $T$ is independent. For a uniform $s$-vector $U$, the
relative entropy of $(\theta,B,S,W\theta)$ from $(\theta,B,S,U)$ conditional on $\mathcal G$ equals
\[
 sw-H(W\theta\mid\theta,B,S,\mathcal G)
 \le sw- H(W\mid B,S)/n = I(S;W\mid B)/n.
\]
The common noise channel preserves conditional uniformity on the comparison side. All remaining operations, including
the event, are common channels. Relative entropy decreases under such channels by the log-sum inequality,
applied after adjoining common coins. Even a quantum computation with one final event on this classical
input is a stochastic map to that bit. This proves \eqref{eq:S1}. An unconditional failure bound $\epsilon$
translates to at most $\epsilon/(1-2^{-n})$ on $\mathcal G$. No hardness assumption was conditioned on
$\mathcal G$. $\square$

\noindent\textbf{Costs and amortization.} If there are $L_{\rm off}$ bits of offline descriptions and $Q$
online descriptions of at most $L$ bits each with fixed sizes, and $h_{\rm priv}=H(S\mid
B,\text{descriptions})$, then
\[
 L_{\rm off}+QL+h_{\rm priv}\ \ge\ n\,d_2(p_1\Vert p_0). \tag{S2}\label{eq:S2}
\]
This follows by the chain rule. For variable sizes, each maximum costs at most one extra bit by counting all shorter
strings too. Prefix-free descriptions may instead be charged by expected length. A description independent
of the fresh matrix and secret can be built into the auxiliary data when their joint independence is
preserved. In particular, an unlimited independent lookup table cannot supply the missing entropy. Setting
$Q=1$ already covers short messages. One can also apply \eqref{eq:S2} to $Q$ challenges to one receiver,
with $W$ the vertical stack of all fresh rows. If conditional on $\mathcal G$ all $Q$ tests succeed together
with probability $1-\epsilon$ and with probability at most $2^{-aQ}$ under uniform responses, then
\[
 L\ \ge\ n(1-\epsilon)a- (n h_2(\epsilon)+L_{\rm off}+h_{\rm priv})/Q
\]
for $\epsilon\le 1/2$. An offline key of any fixed polynomial size can be amortized away if the scheme
supports arbitrary polynomially many calls. Shifting an LWE secret by a known random vector does not change
this accounting. If a shift needs the matrix after summarization, the information used for that operation
must be included.

\noindent\textbf{Sharpness.} When the summary is $W$ itself, the entropy inequality before adding noise
is an equality, and for the noiseless equality event $y=W\theta$ the two probabilities are $1$ and
$2^{-sw}$. With the actual bounded errors of Part II, test that every residual is in $[-T_e,T_e]$. This
gives $p_1=1$, $p_0=((2T_e+1)/q)^s$. Thus $ns(w-\log(2T_e+1))$ bits are necessary for this event and $nsw$
suffice. The ratio stays bounded for the full parameter range in Part II. The noiseless case only
illustrates the sharp information inequality.

\subsection{A path-recovery version}

There is a useful alternative that does not require proving a small verification probability. Put a random
path $X$ in the auxiliary data, separating it from other information $B_0$. Suppose the uniform-response
\emph{classical view} $V$ (including the secret but not necessarily private $S$) is independent of
$X$ given $B_0,\mathcal G$. Conditional on $\mathcal G$ in the structured experiment, suppose the observer
forms a classical estimate of $X$ from $V,B_0$ with error $\epsilon$. The same divergence proof, retaining $X$ and using the
chain rule for relative entropy against a conditional product, gives
\[
 H(S\mid B_0,X)\ \ge\ n I_1(X;V\mid B_0,\mathcal G)
 \ \ge\ n\big(H(X\mid B_0)-h_2(\epsilon)-\epsilon\log |\mathcal X|\big). \tag{S3}\label{eq:S3}
\]
The last step conditions on whether recovery failed. This formulation requires hidden path entropy and
independence in the comparison view. Equation \eqref{eq:S1} avoids both conditions.

\section{Applying the bound to the actual tag switch}

One receiver on a fixed schedule of legal challenges without disclosures suffices. The tag switch has a fresh
$b\times n$ matrix per challenge and translates the response by $(q/2)\pi$ for a planned path. In the
independent-secret experiment test using that extra secret. It is independent of the public projections.

In Part II \S\S~5 and 7.1, with one receiver's independent uniform secret, the tag matrix serves as the
summary. The event of interest is that all $Q$ rounded strings verify as augmented paths. Its conditional
structured probability is one because the tag noise lies inside the rounding margin and every plan is valid.
On the uniform side the rounded strings are independent fair bits given the secret and plans. Every AND
forces two bits and every modular row forces all its carries. Condition on all other bits. Thus the uniform
probability is at most $2^{-Qa}$ for
\[
             a=2G+c_{\rm mod}wu .
\]
In Part II \eqref{eq:3}, $G=2Jh$, $p=h+64D=O(h)$ and $b-a=J+2Jh+(J+1)p=O(G)$, giving $a=\Theta(b)$.

For any implementation with the same event gap and a recoverable summary, \eqref{eq:S2} gives $\Omega(nb)$
amortized online bits after a fixed polynomial offline cost is amortized, hence $\Omega(n^2)$. One may use a
polynomial $Q$ sufficiently large for the specified offline size, still below $2^J$ eventually. This
argument permits arbitrary processing of the response through the indicated channel. If information retained
privately depends on the fresh matrix, \eqref{eq:S2} explicitly accounts for it. The next proof removes this
private-storage condition for a different interface.

\subsection{Exact cost for affine response maps, even with a private matrix}

For the affine tag of Part II there is a second argument that \textbf{does not charge private storage}. This
also bounds changes to its encoding. The inputs are $s$ fresh rows, a uniform unconditioned secret, and $b'$
rounded output positions, possibly concatenated over many challenges. Fix independent auxiliary data $B$.
Unlike \eqref{eq:S1}, here we do not condition on a primitive secret. Before reading the response the
reduction may use the entire matrix $W$ arbitrarily to choose

\begin{itemize}
\item a public description $D_0$ of at most $L_0$ fixed bits, from which the receiver derives a $b'\times n$
matrix $U=U(D_0,B)$,
\item any private offset $d_0$ and intended bits $\pi_0$, and
\item a possibly private mixer $F_0$ from a family $\mathcal F_B$ of at most $2^j$ matrices of size
$b'\times s$, each of full row rank modulo two. The family is fixed independently of $W$.
\end{itemize}

The mixing choice can depend on $W$. All of these choices must be independent of the hidden secret and noise
given $W,B$. Allow arbitrary extra processing, provided the receiver's rounded bits are
\[
        {\rm round}(F_0(W\theta+e)+d_0-U\theta).
\]
Known secret shifts can be included in $d_0$. If all intended bits are recovered except with probability
$\epsilon<1/2$, then
\[
             \boxed{L_0+j\ \ge\ b'nw+\log(1-2\epsilon).} \tag{S4}\label{eq:S4}
\]

The threshold of one half comes from a single incorrect row. Conditional on $W,B$, the choices and the noise,
if $F_0W-U$ has any nonzero row, the secret
contribution to that position is uniform in a nontrivial subgroup of $\mathbb Z_{2^w}$. Every such subgroup
contains $q/2$. Translation by $q/2$ interchanges the two rounded values, even at the half-open endpoints,
so the intended bit succeeds with probability exactly $1/2$. Hence $F_0W=U$ with probability at least
$1-2\epsilon$. For \textbf{each fixed} possible mixer, $F_0W$ is uniform on $b'\times n$ matrices by the
existence of an odd minor and independence of the columns. Union bound over the $2^{L_0+j}$ possible pairs
of descriptions and mixers, before taking account of how either is chosen. This upper bounds the equality
probability by $2^{L_0+j-b'nw}$, proving \eqref{eq:S4}.

In Part II, $F_0=I$, $b'=Qb$ and $j=0$ for the fixed one-user schedule. The issued paths supply the
intended bits. There is no failure in the salted plan. Thus the \textbf{full $bnw$
matrix cost per call} is sharp up to the amortized key cost and the displayed correction. For a single call
with independent receiver data and $\epsilon<1/4$, an integer length needs at least $bnw$ bits, attained by
sending the matrix. This also covers an arbitrary deterministic seed expansion with the same affine
response. Selecting or permuting $b'$ distinct rows of a polynomial-size sample table costs at most
$j=\lceil b'\log s\rceil$ in \eqref{eq:S4}. More generally $t_0$ sparse coefficients per row from a fixed
alphabet of size $A_0$ cost at most $\lceil b't_0\log(1+s A_0)\rceil$ by describing padded lists. Only
full-rank choices are counted. A private mixer with high entropy, a response-dependent choice of decoder
matrix, or recovery of just a Boolean flag can leave \eqref{eq:S4} inapplicable. The rare-event result
\eqref{eq:S1} has different hypotheses and does not require an affine response map.

\subsection[Two independent checks on the scope]{T\kern0pt wo independent checks on the scope}

\begin{itemize}
\item If one instead requires reconstructing the hidden \textbf{rounding function} on a uniform tag for a
uniform primitive secret with mean per-bit error $\epsilon\le1/2$, even an encoder seeing the entire pair
$(W,y)$ must use at least $bn(1-h_2(\epsilon))$ bits in a fixed-size description. Give the decoder $y$ for
free and use all $n$ columns of an independent random basis as test secrets. Given $y$ and the basis, the
$bn$ rounded bits of $y\mathbf1^\top-WT$ are independent fair bits. Conditional entropy after decoding is
bounded by the sum of the binary error entropies, at most $bn h_2(\epsilon)$ by concavity. This argument
requires preservation of the rounded bits, stronger than preservation of one Boolean predicate.
\item For lossless serialization of this exact scheme the uniform $b$-by-$n$ matrix already has conditional
entropy $bnw$ given the public key. Inequality \eqref{eq:S4} explains why changing the description to a
deterministic short seed while keeping the affine response rule and the success guarantee faces the same
cost. In the common native-width profile, fix any permitted $j_\ell$ and schedule. The raw outer code
description is independent of the fresh response rows and can be sampled in the auxiliary data. The
resulting header includes the tag matrix.
\end{itemize}

\section{A separate public-key bound for hidden gadget projections}

Consider just one $d$-row slot $A$ and the $d$ columns corresponding to the unit powers in each of $D$
public projections. Write these blocks as
\[
 X_i=A R_i+\xi_i I_d\pmod q ,\quad 1\le i\le D .
\]
The $R_i$ may be arbitrarily correlated with one another, with any support. For $d\ge2$, assume their joint
law is independent of a uniform $A$ and the independent fair bit vector $\xi$. More generally, retaining
independence from $\xi$, it suffices that the law of $A$ and the unshifted blocks is invariant under
simultaneous left multiplication by invertible matrices. Assume
\[
 {\rm TV}((A,\xi,X),(A,U_D,X))\le\epsilon
\]
where $U_D$ is a fresh independent fair vector. This is the statistical secret-hiding property used at
identification. We give the conversion for the actual slot distribution below.

\begin{samepage}
\noindent\textbf{Claim.} The public blocks together with $A$ are within $4Dd^2\epsilon$ of
$(A,\text{independent uniform blocks})$ in the invariant experiment. In particular a fixed-length
description recovering the blocks given $A$ with failure $\gamma$ has length at least
\[
 Dd^2w+\log(1-\gamma-4Dd^2\epsilon)
\]
when the logarithm is defined.
\end{samepage}
Here and in the applications, length counts fixed-length bit strings, not expected code lengths.

\noindent\textbf{Proof.} Hiding a single bit gives approximate invariance under translation. Write $Z_i=A R_i$.
Flipping bit $i$ in the joint law of $(A,\xi,X)$ costs at most
$2\epsilon$ by comparing through the product law. Subtract the bit shifts conditional on $\xi$. The two
directions of a unit translation have the same distance, so $(A,Z)$ is within $2\epsilon$ of its translate
by $I_d$ at block $i$ alone. Invariance under simultaneous left multiplication gives the same bound for every
invertible translation at that block. Any $aE_{jk}$ is the difference of two invertibles for $d\ge2$. For
$j\ne k$ use $I+aE_{jk}$ and $I$. For $j=k$, right-multiply the off-diagonal pair by a column swap. Hence
translating one entry costs at most $4\epsilon$. Telescope over the $Dd^2$ entries and average the
translation uniformly. This gives the claim. For a uniform target, any decoder with $L$ input bits succeeds
with probability at most $2^{L-Dd^2w}$, also for randomized decoding by averaging. Transfer back by
statistical distance. $\square$

For the real key in Part II \S~3, take the first $d$ rows and, for each layer, the unit-power column of each
of the first $d$ coordinate gadgets. This fixes public slot zero regardless of the retained secret selector.
Its $A$ is within $\alpha=(g_0+1)\delta$ of uniform, since the two prefix types separately have that bound
after adding the dependent last column. Masks are independent of $A,\xi$. For a uniform $A$, fixing the
subtracted bits of the ternary masks leaves at least $g_0+64D$ independent first bits in each column. The
collision bound gives distance at most $Dd\delta$ of $(A,\xi,X)$ from $(A,\xi,\text{uniform blocks})$, so
one may take $\epsilon=2Dd\delta$ for hiding in the invariant experiment. Transfer the block conclusion back
to the real law at cost at most $2\alpha$ by replacing $A$ on both sides. A length-$L$ key description
recovering these blocks with failure $\gamma$ therefore satisfies
\[
 L\ge Dd^2w+\log(1-\gamma-8D^2d^3\delta-2\alpha).
\]
The term $Dd^2w=n(n+1)^2w^2$ gives $\Omega(n^3)$ even if this slot matrix is free. For uniform $A$,
generating masks from a short independent seed preserves the invariance condition. The result requires
statistical hiding and enough public information to reconstruct the blocks. It leaves open evaluation
mechanisms without those requirements.

\noindent\textbf{Stronger count for the given distribution.} For a literal encoding one may use the entire
projection law. Each slot has a uniform first $a_0$-column block in either prefix type. The empty-subset
argument of Part II \S~4.2 applies directly in this case as well. Conditional on the other key data
generated before the masks, the mean TV cost to replace the $D$ full projection arrays by independent
uniforms is at most $\beta$. Their total length is $Dv^2w^2$ and the independent evaluation seeds contribute
$2DP_0 f_s$ additional uniform bits. Thus a description recovering these arrays and seeds, given all the
preceding data, with failure $\gamma$, needs at least
\[
          Dv^2w^2+2DP_0 f_s+\log(1-\gamma-\beta)
\]
bits when the logarithm is defined. This extra conclusion uses the specific generation rule. The symmetry
argument above permits correlated masks.

\section{The authentication cost is separable}

To isolate the cost of authentication, consider the candidate-record rule in the version 1.2.0
comparison~\cite{PengWu120}, with radius $R_0=64p\rho$, $\rho=16\lceil\sqrt{ph}\rceil$ and
$p,h=\widetilde\Theta(n)$ in the earlier notation. Its declared cap on the norm of a submitted relation was
$\widetilde\Theta(n^2)$. Requiring $q/8\ge16U_*\lceil\sqrt{T_eD}\rceil$ at that cap costs
$\widetilde\Theta(n^3)$ in the narrower profile. This arithmetic gives a restriction only on those
sufficient parameters.

In Part II, \S~5.3 gives a signed binary relation of norm at most $\sqrt H=\widetilde O(\sqrt n)$ for every
filtered address. The same tail condition now costs only $\widetilde O(n\sqrt{T_e})$, hence $\widetilde
O(n^{3/2})$ for $T_e=L$. There is no record volume ratio or sampler failure. The calculation in Part I still
forces the cubic order for the joint packet. Thus a reduction in the authentication cost alone cannot reduce
the modulus exponent for this architecture.

\section{Which quantum games are covered?}

A replay can be excluded, decrypted or tested against a private record. Which of these occurs depends on
both the challenge map and the decryption interface.

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}R{.27\linewidth}Y@{}}
\toprule
Source and definition & Challenge and replay semantics \\
\midrule
BZ~\cite[Def.~4.6]{BZ} & Classical left/right challenges; quantum XOR decryption rejects challenge ciphertexts. \\
CEV~\cite[Def.~3]{CEV} & Real encryption retains the input and XORs a fresh ciphertext; real decryption is unrestricted. For both the circuit and literal swaps a match in the final private record returns the submitted message. \\
BGS~\cite[Def.~25]{BGS} & A consumed Type-2 input, purified tag, validity and class measurements, and a one-sided Test/Fake score. Ordinary classical decryption is also available. \\
\bottomrule
\end{tabularx}
\end{center}

Section~8 of the revised BGS paper~\cite{BGS} discusses the comparison with CEV as an open question. That
discussion is not an equivalence theorem. Neither published single-key game uniquely fixes multi-user
corruption or multi-challenge extensions of the other. The conventions in Part II \S\S~1, 11 and 12
specialize to their respective single-user cases. They allow arbitrary challenge and workspace entanglement.
A receiving identity and a native challenge width are classical. A coherent choice of the protocol command,
or a superposition of requests for disclosure, would specify another experiment.

\subsection{Information that a fixed-tape isometry can retain}

Fix a key and tape with images $C_x$ for basis messages $x$. For the consumed isometry with positive
amplitudes, a private dilation sending $|x\rangle$ to $|C_x\rangle|l_x\rangle$ acts after private trace on a
matrix unit as
\[
 |x\rangle\langle x'|\ \longmapsto\
 \langle l_{x'}|l_x\rangle |C_x\rangle\langle C_{x'}|.
\]
Every overlap must be one for the specified isometry to remain correct on arbitrary inputs. Normalization
then forces all private vectors to coincide. This includes mixed private memory by purification. Keeping a
readable record of the selected basis value would instead remove the off-diagonal terms. The independently
sampled classical tape can of course be kept.

There is no exact channel testing whether a given basis string has nonzero amplitude in one unknown state.
The trace distance of $|0\rangle$ and $\sqrt{1-\epsilon}|0\rangle+\sqrt\epsilon|1\rangle$ is
$\sqrt\epsilon$. Certain opposite flags for membership of 1 would have distance one. Contraction rules this
out for $0<\epsilon<1$. Full tape-image membership is a different, efficiently testable predicate. For a
perfectly correct encryption one can recover the candidate plaintext and re-encrypt at the stored tape.

The distinction already affects valid replays. On its own issued basis string fixed-tape XOR exclusion
returns failure, while ordinary decryption in CEV real or BGS Test returns the plaintext. In BGS Test a
properly tagged valid input returns the plaintext with the permuted tag. No postprocessing that simply
identifies these answers makes the channels equal. These facts concern exact maps. A difference of maps
alone does not prove separation of security implications.

\subsection[Two CEV record formulas]{T\kern0pt wo CEV record formulas}

For one fixed tape suppress the message-independent header. Let $Y_u$ be the body for message $u$, and let
$d'$ and $S'$ denote the message and body domain sizes. In the final database basis set
\[
 B_{x,z}=(d')^{-1/2}\sum_u(-1)^{z\cdot Y_u}|x,u,Y_u\rangle,
 \qquad \mu_z=(d')^{-1}\sum_u(-1)^{z\cdot Y_u}.
\]
Conjugation by the transform of the database value register turns the \S~3.3 decompression into the swap of
the empty state with $B_{x,0}$. In that basis adding the query Fourier label becomes the phase modulation
above. The second swap thus changes $B_{x,z}$ by
\[
                   \mu_z(|E_0\rangle-B_{x,0}).
\]
The squared norm of this change is $2|\mu_z|^2$. The stated nonzero-label action of Lemma 2 and Fig. 1 omits
it. At $z=0$ the circuit and literal swaps both produce the empty state. These calculations also apply when the header is
classically stored separately.

\noindent\textbf{Exact criterion.} The circuit and literal swaps agree on every input for a fixed tape iff $Y_U$ is
uniform on the whole body group for uniform $U$. Indeed the nontrivial Fourier coefficients of this
distribution are exactly the $\mu_z$. If they vanish, Fourier inversion gives the uniform law, and the
converse follows by summing a nontrivial character. If the body map is injective this requires a bijection.
The sparse injection in Part II therefore needs the comparison in Part II \eqref{eq:22}. The bound averages
over the fresh hidden code in the dummy experiment.

For another way to see the normalization, write $|\overline Y\rangle=(d')^{-1}\sum_u|Y_u\rangle$, an
unnormalized vector. Inverse Fourier transformation of \eqref{eq:21} at a blank body target gives
\[
 |\overline Y\rangle|E_0\rangle+
 (d')^{-1/2}\sum_v (|Y_v\rangle-|\overline Y\rangle)|x,v,Y_v\rangle .
\]
For the following weights only, assume distinct images; the Fourier criterion needs no injectivity.
For each output $Y_u$ the empty component has squared norm $1/(d')^2$. The nonempty component for $v=u$ has
squared norm $(1-1/d')^2/d'$, and each remaining component has squared norm $1/(d')^3$. Together they give
$1/d'$. These are joint output-record weights, even though the ciphertext marginal alone has a simple
interpretation. This explains why a comparison of immediate challenge marginals cannot settle the decryption
game.

The theorem for the literal swap chooses $\ell\ge64D$ to make the resulting statistical cost fit the same
final decision bound as the other comparisons. The domain for the challenge and the substitute is all
$2^\ell$ native messages. Padding an application string does not identify this with a small native-domain
game. The circuit theorem and BGS theorem have no such minimum beyond one positive bit. The construction
claim does not require a converse about all possible small-domain schemes.

\subsection{The BGS qualifications}

\begin{itemize}
\item \textbf{Revision.} The valid-query class measurement of Fig. 17 is already present in Test. It permits
the survival argument of Part II \S~12.4 without inserting another measurement into a coherent query. Fig.
19 uses the equality projector $\sum_x|x,x\rangle\langle x,x|$. On $|u,u\rangle$ it has expectation one,
whereas the rank-one maximally entangled projector has expectation $1/d'$. The distinction is material.
Appendix E of the revised paper explains the change.
\item \textbf{Score.} The required bound is on Test win minus Fake cheat. A certain detection can coexist
with a fair final Test guess. Taking an absolute value would change the security statement. The use of upper
and lower scores at the first hit is justified in the indicated directions only.
\begin{samepage}
\item \textbf{General PKE.} Definition 18 is the separate game for strongly decryptable schemes. That
interface requires unique recovery of both message and raw coins on the full image. The ignored bits in
\eqref{eq:17} alone make that inverse impossible for these algorithms. Definition 25 handles arbitrary PKE
via purification. Even with perfect correctness the auxiliary tag, coherent inverse on valid inputs and
measured failure branch still have to be simulated.
\item \textbf{Permutation.} For each public polynomial clock the challenger in Part II \S~12 chooses one
efficient PRP with that clock as a parameter. The PRF mask makes the family a post-quantum PRP under the
same LWE assumption. The independent polynomial gives the statistical guarantee within the clock. The PKE
never accesses such a permutation. The result is also proved for a uniform tag permutation as an experiment.
Part II \S~12.5 gives a separate asymptotic theorem for one fixed, clock-independent family. Its extra
allowance includes a square root of a computational advantage. No tight LWE bound for every externally
chosen PRP follows from that argument. Classical PRP indistinguishability alone would not authorize an
arbitrary coherent inverse-validation switch. Removing unseen tags before changing the table law is
essential.
\end{samepage}
\end{itemize}

\unnumbered{Conclusion}
For $T_e=\Theta(n)$, the salted tree brings the authentication requirement below cubic order. The joint word still forces a cubic modulus up to logarithmic factors, and the construction attains it with perfect correctness and the same final reduction loss. A smaller exponent would therefore require a change elsewhere in this proof. Two possibilities left open by the bound are to evaluate all tag rows jointly or to replace statistical extraction by a computational argument.

\unnumbered{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, formulated the algorithmic framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, verification scripting, and manuscript preparation.

\end{document}